\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\title[Higher differences of trinomial sums]{Exact boundary terms and higher differences\\ of weighted trinomial sums}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\hypersetup{pdftitle={Exact boundary terms and higher differences of weighted trinomial sums},pdfauthor={Vedran Menđušić and Santiago Pineda Montoya}}
\date{30 December 2026}
\begin{abstract}
For two weighted products of trinomial coefficients we express a prime
dilation error as an analytic row at the upper endpoint times a column
of adjacent coefficients. We prove congruences for differences of
arbitrary order and exhibit primes where several of the resulting
exponents are exact at every height. A formula in the base-$p$ digits
of the multiplier decides sharpness from finitely many residues. A bound from factorial valuations preserves every additional power through order $p-2$. The first example uses two rational
parametrizations. The second uses reflection of an elliptic differential
equation at its midpoint. We also prove a general result on finite
differences of matrix recursions. It works in every finite rank and
allows singular constant matrices. A reflection formula for the Gauss equation with
complementary upper parameters gives simultaneous congruences for
the truncated value and its first moment. For either trinomial sum,
every prescribed difference has a definite real sign. At a fixed
multiplier and order its valuations are eventually affine along each
admissible progression of heights. Two adjacent orders can detect
a simple analytic zero, as happens at $17$ in the second example.
For generalized hypergeometric sums we allow arbitrary $p$-integral
upper and lower parameters with defined coefficients. A shift of
selected short lower parameters gives an exact moment transport.
We compute its determinant, determine the row space and elementary factors at the cusp, and bound higher
differences along parameter orbits.
For general nonlinear contractions we characterize the shortest uniform jet filter over all initial columns, allowing distinct rates in different coordinates.
\end{abstract}
\maketitle

\tableofcontents
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[thm:double-family]{\ref*{thm:double-family}~two families}
$\cdot$ \hyperref[thm:gaussmain]{\ref*{thm:gaussmain}~Gauss transfer}.\par\endgroup\medskip

\section{Introduction}
The prime dilation in \cite{CompII} gives a matrix, a primitive and,
on a supersingular disc, two progressions of moments. The two
constructions in \cite{CompIV} produce transitions directly from
blocks or from a given weight identity. Here we ask what can
be recovered from one row of either transition. For the original
N6 and N16 problem, Section~\ref{sec:guide13} keeps track of
each error. Proposition~\ref{p:linked16} allows the same error
source to occur in more than one slot.

The main question is what can be recovered from the error in replacing
a sum of length $mp^r$ by a multiple of a shorter sum. Suppose the error
has a factor $m^2p^{2r}$. To predict another digit after changing $r$,
one needs information on the quotient. We obtain it by keeping the
upper limit in a telescoping identity. The values of the summand and its
neighbours at this limit form a column. The constant term of the matrix
relating the column at $n$ to the one at $pn$ determines a difference
operator, and successive Taylor coefficients determine its precision.

\subsection{The two sums}
For integers $b,c$ define
\[
 T_n(b,c)=[u^0](u+b+c/u)^n
  =\sum_{0\le j\le n/2}\binom n{2j}\binom{2j}j b^{n-2j}c^j,
 \qquad T_{-1}=0,\qquad C_n=\binom{2n}{n}.
\]
For a prime $p$, positive integer $m$ and $r\ge0$, put
\[
 \begin{aligned}
 W^{(6)}_r(m)&=\sum_{n=0}^{mp^r-1}
   (756n+173)\frac{C_n T_n(16,162)^2}{8800^n},\\
 W^{(16)}_r(m)&=\sum_{n=0}^{mp^r-1}
   (140n+39)\frac{T_n(2,49)T_n(24,294)^2}{(-60000)^n}.
 \end{aligned}
\]
We call these N6 and N16, respectively, following the numbering of
our two evaluations in the setting of \cite{SL,FP}. For N6 let $p>11$ and
$\sigma=(-11/p)$. For N16 let $p>7$ and $\sigma=(-3/p)$.
The parentheses denote the Legendre symbol. For either sum write
\[
 d_r(m)=W_r(m)-p\sigma W_{r-1}(m)\quad (r\ge1),
 \qquad (Ed)_r=d_{r+1}.
\]
The height $r$ changes under $E$, while the multiplier $m$ is fixed.

For $j\ge0$ define the arithmetic function
\[
 \omega_p(j)=\min_{d\ge j}(d-v_p(d!)),\qquad
 w(k)=\omega_p(k+1)-1.
\]
The minimum is finite since $v_p(d!)\le d/(p-1)$. Its first values
give $w(k)=k$ through $k=p-2$.

\begin{maintheorem}\label{thm:double-family}
Let $h=2$. One may also take $h=1$ in N6 when $(-2/p)=1$ and in
N16 when $p\equiv1,7\pmod{24}$. For every $k\ge0$ put
\[
  L_k=\prod_{i=0}^{k-1}(E^h-p^{h(2+i)}),\qquad
  D_k=h\bigl(2k+\tbinom{k}{2}\bigr).
\]
Then, for every $m,r\ge1$,
\[
 C_{k,r}(m)=\frac{(L_kd)_r(m)}
  {m^{2+k}p^{(2+k)r+D_k-k+w(k)}}\in\Z_p .
\]
In fact
\[
 C_{k,r+h}(m)-C_{k,r}(m)=mp^{r-1+w(k+1)-w(k)}C_{k+1,r}(m).
\]
\end{maintheorem}

For $h=2$ the first three congruences are
\[
 \begin{aligned}
 d_r&\in m^2p^{2r}\Z_p,\\
 d_{r+2}-p^4d_r&\in m^3p^{3r+4}\Z_p,\\
 d_{r+4}-(p^4+p^6)d_{r+2}+p^{10}d_r&\in m^4p^{4r+10}\Z_p.
 \end{aligned}
\]
For $k<p-2$ the normalized difference in the theorem is divisible by
$mp^r$. One calculation for each initial residue class of $r$ modulo
$h$ can thus prove sharpness at every height. Subtraction at $m+1$
and $m$ gives the corresponding powers of $p$ for aligned blocks. The
powers of $m$ in the individual prefix estimates must stay inside that
subtraction.

\subsection{Background and plan}
The series belong to the program of \cite{SL,FP,VI}. Further background
on distinguished Frobenius lifts is given in \cite{BV}. Vedran Men\dj{}u\v{s}i\'c
found the two-step congruences and splitting cases, and supplied the
zero-digit argument yielding the weight $w$. The two calculations
appear here in full. The scalar precedents include \cite[Theorems 10.1--10.3]{SPblock} and
the endpoint calculations in \cite{SPdigit,SPmult}. Section~\ref{sec:guide13} recovers his original
transfer from a sharp error formula for time-dependent matrices.
We make no claim
of priority for the initial congruences.

Section~\ref{sec:jets} proves a general result on matrix recursions by
successively removing one coefficient of a row. Section~\ref{sec:digit}
constructs such recursions for trinomial products. The finite quotient
in Section~\ref{sec:quot} separates the analytic calculation from the
choice of the weight in the sum. Sections~\ref{sec:n6} and
\ref{sec:n16} identify these weights. In Section~\ref{sec:reflect} we
prove the reflection formula needed for N16, including its specialization
at the midpoint. Section~\ref{sec:sharp} completes the proof of
Theorem~\ref{thm:double-family} and gives an exact criterion for sharpness in terms of the digits of $m$.
We also identify the eventual slopes of these valuations. A concrete
example shows that one height can have a larger excess than all later
heights of the same parity. This happens in N16 at $17$. The
finite differences never vanish, by Proposition~\ref{prop:sign}.
The series interpolating them does have a simple nonzero root
on the even class of heights. Theorem~\ref{thm:twoseeds} detects such
a root from a comparison of two adjacent orders.

\subsection{Reflection beyond the two examples}
The parameters $1/4,3/4$ occur in the reduction of N16. To explain
which part survives when we change them, take any odd prime $p$,
$a\in\Z_p$, and let $j\in\{0,\ldots,p-1\}$ represent $-a$ modulo $p$.
Put $a'=(a+j)/p$ and let $(a)_n$ denote the rising factorial.
Write
\[
 b_n(a)=\frac{(a)_n(1-a)_n}{(n!)^2},\qquad
 Z_n(a)=\sum_{l=0}^{n-1} 2^{-l} b_l(a)
             \binom{1}{l/2}.
\]
Both entries are integral since $b_n(a)=\binom{-a}n\binom{a-1}n$.
Section~\ref{sec:gauss} proves the following result.

\begin{maintheorem}\label{thm:gaussmain}
There is a matrix $B_a$ over $\Z_p$ of determinant $p$, diagonal
for even $j$ and anti-diagonal for odd $j$. For a column of restricted
series $U_a$ over $\Z_p$ one has
\[
 Z_{pn}(a)-B_a Z_n(a')=(pn)^2 b_n(a')2^{-n} U_a(n),
 \qquad
 v_p([X^i]U_a)\ge\omega_p(i+2)-2 .
\]
In the diagonal case the top left entry is a unit. In the
anti-diagonal case the lower left entry is a unit.
\end{maintheorem}
For odd $j$ this gives the vanishing modulo $p^2$ of the value at
length $p$, a special case of Zhi-Hong Sun's reflection congruence
\cite{SunLeg}. For even $j$ the first moment vanishes modulo $p^2$.
The simultaneous transport relates both moments at all lengths,
retains the short coefficient, and applies even when $a'\ne a$.
Section~\ref{sec:filters} gives higher differences over periodic
parameter orbits. Theorem~\ref{thm:rankdash} there treats arbitrary
upper parameters in $\Z_p$ when all lower parameters equal one.
The weight on its rank-$d$ endpoint is $\omega_p(d)$, so in particular
the full power $p^d$ survives whenever $d<p$.

When the constant action is invertible and the first
variation is divisible by $p$, Proposition~\ref{prop:phase7}
also determines the optimal order for a fixed starting column.
A leading term can be invisible on that column even when it
survives as a row.

\subsection{Why lower parameters matter}
A lower factorial can contribute a nonunit inside a partial block.
For instance, when $p=5$ the fourth factor of $(1/3)_n$ is $10/3$.
A Taylor expansion of its inverse in the block index can then fail.
In Section~\ref{sec:lower} we move the problematic factor to the
short coefficient. Theorem~\ref{thm:lower} gives an endpoint for
all $d$ moments after this shift. Theorem~\ref{thm:lowerdet} computes
the determinant, including its zeros when parameters coincide after
the dash map. Theorem~\ref{thm:exactrank} further identifies all surviving rows by counting factors at every step of a digit. Theorem~\ref{thm:cuspsmith} computes the full list of elementary divisors at the cusp and the eventual valuations of each factor near it. Proposition~\ref{prop:contiguous} gives the exact
cost of returning to ordinary short moments. For a Gauss series
with lower parameter $2/3$, Corollary~\ref{cor:lowerseven} gives
eleven sharp valuations at $7$ for every multiplier and height.
A single analytic root governs the excess in the twelfth entry.
The proofs concern
finite sums or differential equations with a prescribed normalization.
No geometric comparison of lattices is assumed.

\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[m/.style={draw,rounded corners=1pt,text width=51mm,
align=center,font=\small,inner sep=5pt},e/.style={m,draw=citeblue,dashed},
t/.style={m,fill=black!5,thick},a/.style={-{Stealth[length=2mm]}}]
\node[e] (a) at (-3.25,0) {Hypergeometric identities\\and elliptic transformations};
\node[m] (b) at (3.25,0) {Full digit, lower factors\\and endpoint division};
\node[m] (c) at (-3.25,-1.6) {Two rational curves\\Sections \ref{sec:n6} and \ref{sec:n16}};
\node[t] (d) at (3.25,-1.6) {Gauss reflection\\Theorem~\ref{thm:gaussmain}};
\node[t] (f) at (-3.25,-3.2) {Precision at both parameters\\Theorem~\ref{thm:double-family}};
\node[m] (g) at (3.25,-3.2) {Rows, filters and\\visible recurrences};
\foreach \i/\j in {a/c,b/c,b/d,c/f,f/g}\draw[a](\i)--(\j);
\end{tikzpicture}
\end{center}
The dashed box denotes background identities. Grey boxes give
the two main statements. For the first, carry the primitive
through the reduction and evaluate both ends before iterating.
The second uses the two-component Gauss equation and the
parity of the digit in Section~\ref{sec:gauss}. The later
treatment of general lower parameters moves the nonunit part
of a digit into the short coefficient. The discussion of visible recurrences
also starts independently from abstract integral matrices.
The guarded arithmetic in Section~\ref{sec:sharp} tests the
initial values required for exact orders.

\subsection{The observed transfer before specialization}\label{s:contract}
Consider a finite extension $K/\Q_p$ with integers $O$, the ideal
$I=(X_1,\ldots,X_b)$ of $R=O\langle X_1,\ldots,X_b\rangle$, and
arbitrary data
\[
 \psi\in (p^a I)^b,\quad a\ge1,\qquad M\in R^{d\times d},
 \qquad f\in R^{1\times d}.
\]
Starting at $x\in O^b$, $u\in O^d$, set
$x_0=x$, $u_0=u$, $x_{n+1}=\psi(x_n)$,
$u_{n+1}=M(x_n)u_n$, $y_n=f(x_n)u_n$.
The datum of interest is the observed row of the transfer
$Tg=(g\circ\psi)M$. It need not generate the whole space.
For $t\ge1$ write $T_t$ for its action modulo $I^t$ and
$f_t=f\bmod I^t$. Put $v(x)=\min_j v_p(x_j)$.

\begin{theorem}[The least uniform filter for a contracting observation]\label{t:least}
There is a monic $D_t\in O[Z]$ of degree at most
$d\binom{b+t-1}{b}$ dividing every $P\in O[Z]$ satisfying
\[
 v_p((P(E)y)_n)\ge t(an+v(x))\qquad
 (n\ge0,\ x\in O^b,\ u\in O^d).
\]
Conversely all its integral multiples satisfy this estimate.
It is the monic polynomial of least degree killing $f_t$ under
$T_t$ over $K$. One has $D_t\mid D_{t+1}$. If the homogeneous
degree-$t$ part of $D_t(T)f$ is $h_t$, the quotient
$D_{t+1}/D_t$ is the least monic annihilator of $h_t$ under
\[
 g(X)\longmapsto g(d\psi_0 X)M(0).
\]
The annihilator of zero is $1$. All assertions allow singular
constant matrices and singular linearizations.
\end{theorem}
\begin{proof}
Substitution preserves every $I^j$. In the monomial basis of total
degree below $t$, $T_t$ is an integral matrix of the stated size.
The first linear dependence of the iterated rows over $K$ gives a
monic annihilator. Division with remainder shows it divides every
annihilator over $K$, in particular the characteristic polynomial.
Its roots are integral and its coefficients lie in $K$, hence in $O$.
Division by a monic integral polynomial also preserves the integral
coefficient ring.

Induction gives $y_{n+i}=(T^i f)(x_n)u_n$ for every $i\ge0$.
We have $v(x_n)\ge an+v(x)$ and $u_n$ remains integral. Therefore
if $P(T)f\in I^tR^{1\times d}$ every summand at $x_n$ gives the
required bound. The inequality at $x=0$ means exact vanishing.
Conversely suppose its first nonzero homogeneous part has degree
$j<t$. Some coordinate, selected by $u$ a basis column, is a
nonzero homogeneous polynomial $H$. Since $O$ is infinite there is
$w\in O^b$ with $H(w)\ne0$. Divide out a common uniformizer power
to arrange $v(w)=0$. At $x=p^m w$, $n=0$, the selected term has
valuation $mj+v_p(H(w))$. All later terms have valuation at least
$m(j+1)$. Taking $m>v_p(H(w))$ makes cancellation impossible and
gives a value strictly below $mt$. This contradicts the estimate.

Reduction of jets gives divisibility. Write $P=D_t Q$. The part of
degree $t$ of $P(T)f$ is obtained by applying $Q$ to $h_t$ under the
displayed action, since nonlinear terms of $\psi$ and positive
degrees of $M$ add at least one degree. Vanishing of this part is
equivalent to annihilation modulo $I^{t+1}$. The same minimality
argument gives the quotient.
\end{proof}

The quantifier over inputs matters. With $M=\operatorname{diag}(1,0)$,
$f=(1,1)$ and $\psi=pX$ the universal annihilator is $Z(Z-1)$
already at order one. On the first coordinate alone it is $Z-1$.
If the single variable is $X=mp^n$ and the observation carries
an additional factor $(pX)^s$, then
\[
 (E^i((pX)^s y))_n=(p^{n+1}m)^s p^{si} y_{n+i}.
\]
Consequently the monic degree-$e$ version of the filter for this
scaled sequence is $p^{se}D_t(p^{-s}E)$ where $e=\deg D_t$.
The subsequent one-variable section refines the resulting lower bound by retaining
the content ideal of the initial vector, the coefficient weights
and a freely chosen step. It applies even when only a restricted
set of starting columns is available.

\subsection{Coordinates with distinct contraction rates}
The unweighted argument is closely related to the directional test
in \cite[\S16]{CompIV}.
We specify an extension that avoids keeping every monomial up to
one common total degree. Fix integers $w_j\ge1$ and $a\ge1$.
Give $X^\nu$ weight $w\cdot\nu$ and write $I_t$ for the ideal of
terms of weight at least $t$. Put
$\rho(x)=\min_j v_p(x_j)/w_j$. Use the same recursion as above,
now assuming only $\psi_j\in p^{aw_j} I_{w_j}$.

\begin{theorem}[Weighted observation]\label{t:rates}
The shortest monic uniform filter at target
$t(an+\rho(x))$ is the minimal annihilator of the observed row
modulo $I_t$. Its degree is at most
$d\,\#\{\nu\ge0\mid w\cdot\nu<t\}$. It divides the next filter.
The quotient is the minimal annihilator of the weight-$t$ residual
row under substitution of the weight-$w_j$ parts of $\psi_j$
followed by multiplication by $M(0)$. In particular this graded
substitution can be nonlinear.
\end{theorem}
\begin{proof}
Every monomial in $\prod_j\psi_j^{\nu_j}$ has weight at least
$w\cdot\nu$, and its coefficient is divisible by $p^{a w\cdot\nu}$.
Hence the filtered operator exists and
$v_p(\psi_j(x))\ge w_j(a+\rho(x))$. Iterating gives
$\rho(x_n)\ge an+\rho(x)$. A row in $I_t$ has valuation at least
$t\rho(x_n)$ upon evaluation, proving sufficiency.

For necessity take the least surviving weight $b<t$ and select one
nonzero coordinate of its initial form $H$. Choose $v$ in the
product of the unit groups of $O$ with $H(v)\ne0$. Indeed a polynomial
vanishing on this product of infinite sets is zero by induction in
the number of variables. Set $x_j=p^{mw_j}v_j$. Then $\rho(x)=m$,
the selected term has valuation $mb+v_p(H(v))$, and all remaining
terms have valuation at least $m(b+1)$. At $n=0$ the target $mt$
fails for sufficiently large integers $m$. The integral finite matrix
argument of Theorem~\ref{t:least} now applies with the truncated
weighted basis. On the next graded piece any higher part of
$\psi_j$ increases weight strictly, as does any nonconstant entry
term of $M$. This gives exactly the asserted quotient.
\end{proof}

For weights $(1,2)$ let $\psi=(pX,p^2(Y+X^2))$, $M=1$, $f=Y$.
The filter is $1$ through target two. At weight two the operator
sends $Y$ to $p^2Y+p^2X^2$ and $X^2$ to $p^2X^2$. Thus the new
factor is $(Z-p^2)^2$, since applying the linear factor once gives
$p^2 X^2\ne0$. Direct iteration gives
$y_n=p^{2n}(y_0+n x_0^2)$ in scalar-coordinate notation. Keeping
only the ordinary linear part would lose one factor.

\section{Finite differences from Taylor coefficients}\label{sec:jets}

Let $O$ be the ring of integers of a finite extension of $\Q_p$, with
$v(p)=1$. Write $O\langle X\rangle$ for the restricted series, those
whose coefficients tend to zero. Give this ring the supremum norm on
coefficients. For a nondecreasing subadditive function
$w\colon\Z_{\ge0}\to\Z_{\ge0}$ with $w(0)=0$, put
\[
 \mathcal A_w=\{g\in O\langle X\rangle\mid
      [X^i]g\in p^{w(i)}O \text{ for all }i\}.
\]
This is a closed subring since $w(i)+w(j)\ge w(i+j)$.
The row of a difference may have a different weight. If $l$ is
nondecreasing with $l(0)=0$ and
\begin{equation}\label{eq:compat-w}
             l(i)+w(j)\ge l(i+j)\qquad(i,j\ge0),
\end{equation}
let $\mathcal M_l$ consist of the restricted series with coefficients
in $p^{l(i)}O$ in degree $i$. It is a module over $\mathcal A_w$
by coefficient convolution. The choice $l=w$ is allowed.
Write $\mathcal R_b$ for the case $w(i)=\min(i,b)$. Use the same
notation over complete coefficient rings when the parameter varies.

\subsection{Successive cancellation}
Let $V(n)$ be a column in $O^d$ and $d_r(m)$ a scalar, for
$n,r,m\ge1$. Here $d$ in a dimension denotes a positive integer.
Suppose for an integer $s\ge0$, a square matrix $M$ over $\mathcal A_w$ and a row $f$ over $\mathcal M_l$ that
\begin{equation}\label{eq:input}
 V(pn)=M(n)V(n),\qquad
 d_r(m)=(pN)^s f(N)V(N),\qquad N=mp^{r-1}.
\end{equation}
Write $J=M(0)$ and $I_m=\sum_{\nu=1}^d O V_\nu(m)$.
Fix $h\ge1$ and put
\[
 M_h(X)=M(p^{h-1}X)\cdots M(pX)M(X).
\]
Take a row $g\in\mathcal M_l^{1\times d}$ whose terms of degree
less than $i$ vanish. On this submodule define
\[
 (\mathcal T_i g)(X)=p^{-hi}g(p^h X)M_h(X).
\]
In degree $j\ge i$ the substitution and division multiply each
coefficient by $p^{h(j-i)}$. Thus the operator preserves the submodule
and acts on the coefficient of degree $i$ by right multiplication by
$J^h$.

\begin{theorem}\label{thm:boundary-analytic}
Start with $f_0=f$. At stage $i$ take a monic polynomial $P_i$
of degree $e_i$ in $O[T]$ satisfying
\[
    ([X^i]f_i)P_i(J^h)=0,\qquad f_{i+1}=P_i(\mathcal T_i)f_i.
\]
Such a choice always exists. For $k\ge0$ put
\[
 D_k=h\sum_{i<k}(s+i)e_i,\qquad
 L_k=\prod_{i<k}p^{h(s+i)e_i}P_i(p^{-h(s+i)}E^h).
\]
Then
\begin{equation}\label{eq:bound-hierarchy}
 (L_kd)_r(m)\in m^{s+k}p^{(s+k)r+D_k-k+l(k)} I_m .
\end{equation}
On dividing the left side by the two displayed powers of $m,p$,
respectively, the quotient $C_{k,r}(m)$ satisfies
\begin{equation}\label{eq:stabilize}
 \big(P_k(E^h)C_k\big)_r(m)=
 m p^{r-1+l(k+1)-l(k)} C_{k+1,r}(m).
\end{equation}
No hypothesis on the determinant of $J$ is needed.
\end{theorem}

\begin{proof}
The characteristic polynomial of $J^h$ always works. If the observed
coefficient vanishes, $P_i=1$ also works. Induction using the action
in degree $i$ gives $f_i\in X^i O\langle X\rangle^{1\times d}
\cap\mathcal M_l^{1\times d}$. We claim the exact equality
\[
 (L_id)_r(m)=p^{D_i}(pN)^s f_i(N)V(N).
\]
It is \eqref{eq:input} for $i=0$. When $r$ increases by $h$, the
right side becomes
\[
 p^{D_i+h s}(pN)^s f_i(p^hN)M_h(N)V(N)
 =p^{D_i+h(s+i)}(pN)^s(\mathcal T_i f_i)(N)V(N).
\]
Iterate this identity for each power in $P_i$ and multiply by
$p^{h(s+i)e_i}$. This proves the claim for $i+1$ and shows that the
polynomial in $E$ has integral coefficients despite its notation.
Since $l$ is nondecreasing,
\[
 f_k(X)=p^{l(k)}X^k g_k(X),\qquad
 g_k\in O\langle X\rangle^{1\times d}.
\]
The entries of $V(N)$ belong to $I_m$ by the recursion. Now
$(pN)^s N^k=m^{s+k}p^{(s+k)r-k}$, giving
\eqref{eq:bound-hierarchy} with $C_{k,r}=g_k(N)V(N)$.
Finally the factor $p^{(s+k)r}$ in the normalization cancels the
scaling of $E^h$ at stage $k$. The ratio of the next normalization to
the current one, divided by $p^{D_{k+1}-D_k}$, is exactly the factor
on the right of \eqref{eq:stabilize}.
\end{proof}

In particular $J^h=I$ permits $P_i=T-1$ for every $i$. If $J$ is an
involution, one can alternatively use $h=1$ and $P_i=T^2-1$. A
coefficient supported on one eigenspace needs only $T-1$ or $T+1$
at that stage. For a prescribed $k$ the first $k$ Taylor coefficients
of the input suffice to determine all the polynomials used in $L_k$.

\subsection{An alternative when the constant matrix is invertible}
Suppose $J\in\mathrm{GL}_d(O)$ and $w(1)\ge1$. The rows may then be
chosen independently of the preceding cancellations. Put
\[
 U_t(X)=J^{-t}M(p^{t-1}X)\cdots M(X),\qquad U_0=I.
\]
Indeed $U_{t+1}-U_t$ contains
$M(p^tX)-J\in p^{t+1}XO\langle X\rangle^{d\times d}$ between integral
factors. The limit $U$ is over $\mathcal A_w$ and $U-I$ is divisible
by $pX$, so the geometric series gives an inverse over the same ring.
Passing to the limit in $U_t(pX)M(X)=JU_{t+1}(X)$ gives
\[
 U(pX)M(X)=JU(X),\qquad
 d_r(m)=m^sp^{sr}\sum_{j\ge0}N^j a_j J^{r-1}U(m)V(m),
 \quad a_j=[X^j](fU^{-1}).
\]
One can now choose $a_iP_i(J^h)=0$. The powers of $J$ commute and,
after extracting $p^{D_k}$, the factor on the right of $a_j$ for
$j\ge k$ is $\prod_{i<k}P_i(p^{h(j-i)}J^h)$ before $J^{r-1}$.
All smaller degrees cancel. This also proves
\eqref{eq:bound-hierarchy} directly.

A simple example shows why the coefficient argument is useful.
Take $J=\operatorname{diag}(1,p)$ and $M(X)=J+pX E_{21}$, where
$E_{21}$ has only a $1$ in position $(2,1)$. A change of basis
$U=I+XU_1+\cdots$ as above would require
\[
      JU_1-pU_1J=pE_{21}.
\]
Its left side has zero $(2,1)$ entry. Theorem~\ref{thm:boundary-analytic}
still applies, even though this first linear equation is inconsistent.

\subsection{The first visible degree for a fixed initial column}
\label{sec:phase7}
For an invertible constant term the same change of frame determines
which formal cancellations can be detected along an actual orbit.
Keep $J,U,a_j$ and the hypotheses of the preceding subsection.
Fix $m\ge1$ and set $y=U(m)V(m)$. Put
\[
 W_m=\operatorname{span}_K\{J^i y:0\le i<d\},\qquad K=\operatorname{Frac}(O).
\]
Cayley--Hamilton makes this space stable under $J$ and $J^{-1}$.
For $P\in O[T]$ write $b_j=a_jP(p^{s+j}J)$.
An empty observed space is allowed.

\begin{proposition}\label{prop:phase7}
For $k\ge1$ the estimate
\[
      v((P(E)d)_r(m))\ge(s+k)r-O_m(1)
\]
holds for all $r$ if and only if $b_j|_{W_m}=0$ for every $j<k$.
If $j_0$ is the first visible index, meaning that
$b_{j_0}|_{W_m}\ne0$, the lower limit of
$v((P(E)d)_r(m))/r$ is $s+j_0$. If no such index exists,
the sequence vanishes. For each fixed precision $p^A$, $A\ge1$,
the normalized leading residues are eventually periodic.
\end{proposition}
\begin{proof}
Expanding the conjugated system gives exactly
\[
 (P(E)d)_r(m)=m^sp^{sr}\sum_{j\ge0}N^j b_j J^{r-1}y,\qquad
 N=mp^{r-1}.
\]
All terms are integral after removal of the common factor.
This proves sufficiency and the zero assertion. If $j_0$ exists,
remove also $N^{j_0}$. The tail then belongs to $p^{r-1}O$,
so for $r>A$ the resulting residue equals
$b_{j_0}J^{r-1}y\bmod p^A$. Its period divides the order of $J$
in the finite group $\mathrm{GL}_d(O/p^A O)$. Some member
$b_{j_0}J^i y$, $0\le i<d$, has finite valuation $c$. Choose
$A>c$. On the progression $r-1\equiv i$ modulo this order the
valuation of the normalized sequence is exactly $c$ for all
$r>A$. Undoing the factors proves the lower limit and necessity.
\end{proof}

Consequently the shortest monic filter for this multiplier through
degree $k-1$ is the least common multiple of the minimal row
polynomials of $a_j|_{W_m}$ for $p^{s+j}J|_{W_m}$, $j<k$.
Indeed the condition on each row defines its polynomial annihilator
ideal. Each monic generator is integral because it divides the
characteristic polynomial of an integral matrix over $K$ and
$O$ is integrally closed. The same reasoning works simultaneously
on any set of multipliers by taking the sum of their spaces, with
constants in the estimate allowed to depend on $m$. If $J$ is
singular modulo the maximal ideal, recurrence of the initial phase
can fail. Even the scalar $J=p$ introduces an additional slope.

\section{A full digit as a restricted matrix}\label{sec:digit}

For the rest of the trinomial construction assume $p\ge11$.
A digit is a fixed residue $k$ in $pn+k$, $0\le k<p$. Our first
goal is a matrix depending analytically on $n$ for each such residue.
A shift of the index from $n$ to $n-1$ makes the residue $k=0$
particularly important.

\subsection{A single factor and its angle}

In a deformation with coordinate $x$ and distinguished point $x_*$ use
$x'=x^p x_*^{1-p}$. Work over the $p$-adic completion of
$\mathbb Z_p[x]$ localized at polynomials taking unit values at
$0,x_*$. A prime on a parameter indicates substitution of $x'$.
We adjoin square roots of units as needed, choosing target roots by
Hensel lifting their source $p$th powers. The computations with radicals
may be made in a finite free algebra of such choices. In fact the
derivative of each quadratic at the chosen root modulo $p$ is twice
a unit, so each lift is unique. We shall use the following elementary
injectivity fact. A rational function over $\mathbb F_p$ whose
denominator is nonzero at zero injects into its Taylor series there.
Thus in the localized completion a zero expansion implies divisibility
by $p$, and repetition gives zero. The same argument works in a free
basis after adjoining the roots. All identities used for specialization
will descend to rational coordinates, except for an explicit auxiliary
curve discussed in Section~\ref{sec:reflect}.

Here are details of the one-factor construction. For a single pair of parameters $(b_0,c)$ with
$c$ and $\Delta=b_0^2-4c$ units, set
\[
 a+a^{-1}=H=b_0/\sqrt c,\qquad a-a^{-1}=\delta=\sqrt\Delta/\sqrt c,
 \qquad D=a\partial_a.
\]
The subscript on $b_0$ distinguishes the trinomial parameter from the
precision bound. Write $P_n=T_n(H,1)$. Constant term extraction and
differentiation give
\[
 P_n=\sum_{l=0}^n\binom nl^2 a^{2l-n},\qquad
 DP_n=n\delta P_{n-1},\qquad D^2P_n=2n(H/\delta)DP_n-n^2P_n.
\]
The last equality also follows from
$(n+1)P_{n+1}=(2n+1)HP_n-n\delta^2P_{n-1}$.

\subsection{Interpolation of the binomial coefficients}
The coefficient of $a^{2l-n}$ in $P_n$ is a square. We compute its
change under one digit by removing multiples of $p$ from factorials.
For $0\leq j,k<p$ define $U_k(y)=\prod_{i=1}^k(py+i)$ and
\[
 L(y)=\sum_{u\ge1}\frac{(-1)^{u-1}p^u}{u}
 \left(\sum_{i=1}^{p-1}i^{-u}\right)\sum_{i=0}^{y-1}i^u ,
\]
where the last sum is its polynomial continuation. Expansion in falling
factorials bounds its denominator by $p^{\lfloor\log_p(u+1)\rfloor}$
at $p$. For $u\le p-2$ the first sum in parentheses vanishes modulo $p$.
For $u=p-1$ the summand has valuation at least $p-2$. For $u\ge p$ use
$u-2\lfloor\log_p(u+1)\rfloor\ge p-2$, checked at $p$ and each subsequent
jump. Thus $L$ is restricted with degree $i$ coefficient in
$p^{\min(i,p-2)}$. Exponentiating a series with these bounds and zero
constant term preserves them. Indeed for a power of order $j<p$ the
factorial denominator is a unit, and for $j\ge p$ one has
$j-v_p(j!)\ge p-1$. The same estimates hold with multiple variables
and total degree. The increment $L(y+1)-L(y)$ is invariant under
$y\mapsto-1-y$ by reversal of the $p-1$ factors. Hence $L$ is odd by
its initial value and density of the integers.

More explicitly, for $m\ge0$ the product of the integers between
$1$ and $pm$ that are prime to $p$ is $((p-1)!)^m\exp L(m)$.
Hence
\[
 (pm+k)!=p^m m!\,((p-1)!)^m\exp L(m)\, U_k(m).
\]
If a residue is negative, write
$(pv-d)!=(pv)!/\prod_{i=0}^{d-1}(pv-i)$ for $0<d<p$, $v\ge1$.
For $v=n-l$, the ratio of squared binomials at indices $(pn+k,pl+j)$
and $(n,l)$ is
\[
 R_{kj}(n,l)=
 e^{2(L(n)-L(l)-L(v))}
 \left(\frac{U_k(n)}{U_j(l)}
 \begin{cases}
 U_{k-j}(v)^{-1}&j\leq k,\\
 pv\prod_{i=1}^{j-k-1}(pv-i)&j>k
 \end{cases}\right)^2 .
\]
This follows by separating the multiples of $p$ in all three factorials.
For the carry $j>k$, the expression vanishes also at $v=0$, where the
upper binomial is zero. Replace $l$ by $(n+D')/2$ in
$\sum_j a^{2j-k}R_{kj}(n,l)$ and multiply the symbol by
$\exp(\log(a^p/a')D')$. Coefficients are held fixed in these operators.
Acting on $P'_n$, the exponential replaces $a'$ by $a^p$, and the
remaining symbol supplies exactly $P_{pn+k}$ by the binomial formula.
For $DP_{pn+k}$ insert $2j-k+pD'$ inside the sum.

\subsection{The apparent division by the index}
We reduce the two symbols just obtained before dividing the derivative.
On reduction to $w'_n=(P'_n,\delta'P'_{n-1})^{\mathsf t}$, each
$(D')^i$ gives polynomial coefficients of degree at most $i$ in $n$.
This follows by induction from the differential equation, differentiating
the coefficients too. The second coefficient contains $n$. Reduction
of a series in two variables converges since high total degrees have
coefficients tending to zero and the differential equation has integral
coefficients in the localized ring. It therefore preserves the bounds $p^{\min(i,p-2)}$ for coefficients
of degree $i$ in $n$. For $k>0$ division by $pn+k$ in the differentiated
output preserves them as well.

The zero digit requires an additional check.
For $k=0$ first take $a'=a^p$ exactly. The term $R_{00}-1$ has total
degree at least three by oddness and cancellation of the linear term.
The carry terms contain $(n-D')^2$. On the solution this equals
$2n(H'/\delta'-1)D'$. The submodule generated by $nD'$ and
$n^3$ on the solution is preserved by $D'$ since
$D'(nD'P'_n)=2n^2(H'/\delta')D'P'_n-n^3P'_n$.
For the terms of degree at least three in $R_{00}-1$ the same conclusion
follows by first reducing $(D')^2$. In detail, among the four
monomials of degree three in $n,D'$, the first two $n^3,n^2D'$
are already in that submodule. The third $n(D')^2$ reduces by
the differential equation. For the fourth, differentiate the two
terms $2n(H'/\delta')D'P'_n$ and $-n^2P'_n$ once. Each result is
in the submodule. Multiplying by $n$ or differentiating proves the
assertion in every larger degree. In the raw basis $w'_n$ all
corrections are consequently in $(n^3,n^2)$ for both output rows.
The two main rows are $(1,0),(0,pn)$. Thus division of the second
output by $pn$ is legitimate and the resulting matrix has constant
term $I$. For a general target the additional angular translation
in the raw basis has constant matrix $I$. Indeed
\[
 \mathrm dw_n=n
 \begin{pmatrix}0&\mathrm d\log a\\
 -\mathrm d\log a&2\mathrm d\log\delta\end{pmatrix}w_n ,
\]
where $w_n=(P_n,\delta P_{n-1})^{\mathsf t}$. Equivalently,
$D w_n=n\left(\begin{smallmatrix}0&1\\-1&2H/\delta\end{smallmatrix}\right)w_n$.
Thus the $j$th derivative for $j>0$ has polynomial degree at most $j$
in $n$ and is divisible by $n$. All coefficient derivatives in this
recursion are integral. The Taylor factor
$\log(a^p/a')^j/j!$ has valuation at least $j-v_p(j!)$.
The angular translation therefore preserves the bounds.
We divide at $a'=a^p$ first, then compose with this translation.
The correction in degree $i+1$ of the second row has valuation at
least $\min(i+1,p-2)$ before division. Dividing by $pn$ leaves
valuation at least $\min(i,p-3)$ in degree $i$. In summary the raw
zero-digit matrix has coefficient bound $p^{\min(i,p-3)}$ after
division by $pn$, constant term $I$, and at the cusp with $a'=a^p$
the lower-left entry starts in degree two.

\subsection{Why the identities hold on matrices}
A vector identity on one solution would usually be insufficient for
passing a differential equation through a matrix. Here, two sequences
of indices tending to zero $p$-adically supply the missing information.

The single-factor identities above hold as matrix identities whenever
differentiation or shift compatibility is needed. To see why, suppose a
restricted row annihilates $w'_n$ for all positive integers. At $n=q,2q$
with $q=p^j$ its values equal its constant term modulo $p^j$. The two
columns modulo $p$ are
\[
 ((H')^q,(\delta')^q)^{\mathsf t},\qquad
 (((H')^2+2)^q,(\delta'H')^q)^{\mathsf t}.
\]
The first entries follow by the power map. For the second use
$P'_{q-1}\equiv(\delta')^{q-1}$, obtained by taking degree $q-1$ in
$(1-2H't+(\delta')^2t^2)^{(q-1)/2}(1-2H't+(\delta')^2t^2)^{-q/2}$.
The next column follows by multiplying the Laurent polynomial of power
$q-1$ by that of power $q$. The determinant is $-2(\delta')^q$, a unit.
The row at zero annihilates both columns modulo $p^j$.
The determinant test over the coefficient ring therefore makes that
row zero modulo $p^j$ for every $j$. Divide the resulting row series
by its variable, which now has zero remainder, and repeat. At the
nonzero integral indices this step merely cancels a nonzero integer
in a torsion-free ring.
This test applies after clearing shift denominators. In particular we
can differentiate and shift before taking products of the matrices.
It also proves invariance of each matrix upon return to the rational
basis $(T_n,T_{n-1})$ under all choices of roots, by testing the same
rational input and output. In this basis one absorbs the factor
$(\sqrt c)^{pn+k}/(\sqrt{c'})^n$ and conjugates by the diagonal scales
$(1,1/\sqrt\Delta)$ and $(1,\sqrt{\Delta'})$. The zero-digit matrix
at $x_*$ now has constant term
$\operatorname{diag}(1,(\Delta(x_*)/p))$.

For any finite number of factors take tensor products, restricting
to symmetric coordinates for repeated factors. Include the argument
$z^n$ by multiplying by $z^k(z^p/z')^n$. The quotient is a principal
unit after cancellation of the simple zero of $z$. The central factor
$C_n$, if present, contributes
\[
 \exp(L(2n)-2L(n))
 \frac{\prod_{j=1}^{2k}(2pn+j)}{\prod_{j=1}^k(pn+j)^2}.
\]
For a power $C_n^e$, $e\ge0$, raise this scalar to the power $e$.
No division by an index occurs here. This proves the claimed bounds
for the complete digit, before moment reduction. The formula also
applies at $n=0$ on all admissible moment rows. The only nonzero
input there is the unshifted coordinate. This follows directly by
taking $l=0$ in the binomial split, and positive shifts of the zero
digit are multiplied by the vanishing source index.

\subsection{A coefficient estimate from finite differences}\label{sec:omega}
We sharpen the estimate at a fixed parameter. No assertion of a
uniform gain on the entire deformation is needed. The elementary
facts about $\omega_p$ in this subsection are valid for every odd
prime. If $d>0$, counting the multiples of $p^i$ gives
$v_p(d!)=\sum_{i\ge1}\lfloor d/p^i\rfloor\le(d-1)/(p-1)$.
Consequently
\[
 \omega_p(j)\ge j(p-2)/(p-1),\qquad
 \omega_p(j)=j\ \ (0\le j<p),\qquad
 0\le\omega_p(j+1)-\omega_p(j)\le1.
\]
For the middle equality note that all terms with $d\ge p$ have
$d-v_p(d!)\ge p-1$. For the last inequality increase a minimizing
$d$ by one. Using two minimizers and the integrality of
$\binom{d+e}d$ gives
\[
                  \omega_p(i+j)\le\omega_p(i)+\omega_p(j).
\]

\begin{lemma}\label{lem:newton}
Let $R(Y)$ be a rational function over $\Z_p$ with unit denominator
at zero and $R\equiv1$ as a rational function modulo $p$. The sequence
$\Phi(0)=1$, $\Phi(n+1)=R(pn)\Phi(n)$ has a unique interpolation in
$\mathcal A_{\omega_p}$.
\end{lemma}
\begin{proof}
Write $\Delta_+ f(n)=f(n+1)-f(n)$, and define
\[
 B_0(Y)=1,\qquad
 B_{i+1}(Y)=\frac{R(Y)B_i(Y+p)-B_i(Y)}p.
\]
Clearing the denominators, the numerator vanishes modulo $p$ as a
polynomial. Induction therefore keeps the denominators units at
zero and the coefficients integral. A second induction gives
\[
 \Delta_+^i\Phi(n)=p^i\Phi(n)B_i(pn).
\]
The series $\sum_{i\ge0}\binom Xi\Delta_+^i\Phi(0)$ converges in
coefficient norm since its $i$th term has valuation at least
$i-v_p(i!)$. It has the asserted degree bounds and takes the required
values by binomial inversion. Uniqueness follows by taking the lowest
nonzero coefficient in the difference and evaluating at $p^j$ for
large $j$.
\end{proof}

For example, if $g_n=\prod_d((dn)!)^{e_d}$ with finitely many integer
$e_d$, $\sum_d d e_d=0$ and $p\nmid d$ whenever $e_d\ne0$, take
\[
 R(Y)=\prod_d\prod_{\substack{1\le i\le pd\\p\nmid i}}
             (dY+i)^{e_d}.
\]
For every block of $p-1$ units the product reduces to $Y^{p-1}-1$,
so $R\equiv1$ by balance. Cancellation of the multiples of $p$
gives $\Phi(n)=g_{pn}/g_n$. This applies to the central binomial
factor. A principal-unit exponential $u^X$, $u\in1+p\Z_p$, also lies
in $\mathcal A_{\omega_p}$ by its exponential series.

\subsection{The sharper zero-digit matrix}
Vedran Men\dj{}u\v{s}i\'c's constant-term argument avoids a loss
from dividing the angular derivative by the index. We spell out why it
gives the same matrix that occurs in the horizontal calculation.

\begin{lemma}\label{lem:zero}
At fixed parameters in $\Z_p$ with $c$ and $\Delta=b^2-4c$ units,
the matrix taking $(T_n,T_{n-1})^{\mathsf t}$ to
$(T_{pn},T_{pn-1})^{\mathsf t}$ has entries in
$\mathcal A_{\omega_p}$. The same assertion holds after tensor
products, repeated symmetric coordinates, central factors and a unit
base.
\end{lemma}
\begin{proof}
Put $q(u)=u+b+c/u$, $E(u)=q(u)^p-q(u^p)$ and
$\Lambda_p(\sum a_j u^j)=\sum a_{pj}u^j$. For $\epsilon=0,1$ and
$n\ge1$ the constant term is
\[
 T_{pn-\epsilon}
  =\sum_{l=0}^{n-\epsilon}\binom{n-\epsilon}{l}
    [u^0]\ q(u)^{n-\epsilon-l} P_{l,\epsilon}(u),
 \quad P_{l,\epsilon}=\Lambda_p(q^{(p-1)\epsilon}E^l).
\]
Indeed apply the binomial theorem to $q^{p(n-\epsilon)}$ and
multiply by $q^{(p-1)\epsilon}$. The outer powers have exponents
divisible by $p$, giving the displayed extraction. Since $E$ is
zero modulo $p$, the coefficients of $P_{l,\epsilon}$ lie in
$p^l\Z_p$. Its support lies in $[-l,l]$ because
$\lfloor(pl+(p-1)\epsilon)/p\rfloor=l$. Constant terms against
any power of $q$ are unchanged by averaging $P_{l,\epsilon}(u)$
with $P_{l,\epsilon}(c/u)$. This average is
$\sum_{i=0}^l a_{li}q^i$, $a_{li}\in p^l\Z_p$, since
$u^j+c^ju^{-j}$ satisfies the recursion with initial terms
$2,q-b$ and successive terms $(q-b)s_{j-1}-cs_{j-2}$.
The $a_{li}$ may depend on $\epsilon$.

Write $X^{\underline j}=\prod_{i=0}^{j-1}(X-i)$. Put
\[
 \begin{aligned}
 R_0&=(0,1),\qquad \Delta R_1=(-X,(2X-1)b),\\
 \Delta R_j&=(2X-2j+1)bR_{j-1}-(X-j+1)^2R_{j-2}\quad(j\ge2).
 \end{aligned}
\]
The ordinary three-term recurrence gives
\[
 R_j(n)\binom{T_n}{T_{n-1}}=
 \begin{cases}(n-1)^{\underline j}T_{n-1-j}&j<n,\\0&j\ge n.\end{cases}
\]
At $j=n$ this is $T_1=bT_0$. At $j=n+1$ the second term has
zero scalar factor and induction then applies. Each row is integral
of degree at most $j$. For $j=l-i$ the following rows yield
$(n-\epsilon)^{\underline l}T_{n-\epsilon-l+i}$ whenever $l\le n-\epsilon$.
\[
 \begin{cases}
 (X-1-j)^{\underline i}R_j & \epsilon=1,\\
 X(X-j)^{\underline i}R_{j-1} & \epsilon=0,\ j>0,\\
 X^{\underline l}(1,0) & \epsilon=j=0.
 \end{cases}
\]
For $l>n-\epsilon$ either the selected row already vanishes on the
column or the scalar falling factorial includes zero. Thus one can
sum these rows over every $l\ge0$, with multipliers $a_{li}/l!$.
Since their degrees are at most $l$, this gives the bound
$\omega_p$ for each entry by normal convergence.

The two-column test in the preceding subsection applies after the
unit diagonal changes to rational coordinates. It identifies the
resulting matrix with the specialized angular matrix, including at
zero by continuity. The remaining operations preserve the bound by
subadditivity, Lemma~\ref{lem:newton} and the principal-unit
exponential for the base.
\end{proof}

\section{The quotient that retains its primitive}\label{sec:quot}

We first use three factors, counting a central binomial coefficient
as one factor. This gives a cubic denominator and explains the order of
the moment reduction. We return to an arbitrary number of factors at
the end of this section.

\subsection{Shift and differentiation}

Use the raw column $V(n)$ of products with a subset $I$ of the
trinomial indices lowered from $n$ to $n-1$. Include $z^n$ and, for
N6 only, $C_n$. The raw shift $V(n+1)=S(n)V(n)$ is the tensor product
of the matrices
\[
 \begin{pmatrix}(2n+1)b_i/(n+1)&-n\Delta_i/(n+1)\\1&0\end{pmatrix},
 \qquad \Delta_i=b_i^2-4c_i,
\]
times $z$ and, for N6, $2(2n+1)/(n+1)$. Identify equal factors by
symmetry. Write $e_I$ for coordinate rows. A moment $N^j e_I$ has
degree $j$ and we use $j\ge |I|$. In particular
$F=e_\varnothing$ (the unshifted row), $N$ on its own abbreviates $Ne_\varnothing$,
and $Z_i=Ne_{\{i\}}$. The derivative $\Theta=x\partial_x$ acts by
the product rule. Its raw one-factor matrix on the column, obtained by
differentiating the generating function, is
\[
 N\ell_i I_2+
 \begin{pmatrix}0&Ne_i^*\\
 -Ne_i^*/\Delta_i&2Nb_i e_i^*/\Delta_i-\Theta\Delta_i/(2\Delta_i)
 \end{pmatrix},
 \qquad \ell_i=\frac{\Theta c_i}{2c_i},\quad
 e_i^*=\Theta b_i-b_i\ell_i.
\]
Add $N\Theta z/z$ on the diagonal for the scalar factor. Write
$\nabla$ for this derivative acting on rows, including the derivative
of their coefficients.

The diagonal term independent of $N$ is essential. For example, the
second entry in the one-factor column is
$(\sqrt c)^N\delta P_{N-1}/\sqrt\Delta$.
Differentiating the last denominator gives precisely the indicated
term. The remaining entries follow from
$\Theta\log a=e^*/\sqrt\Delta$ and the equation for $w_N$.

\subsection{Descending polynomial division}
Define $\mathcal Dg=g(N+1)S(N)-g(N)$ on restricted rows divisible
by $N^3$. The three possible denominators cancel. The coefficient of
$N^j$ in $\mathcal D(N^je_I)$ for $j\ge3$ is $e_I(C-I)$, where
$C=S(\infty)$ denotes the matrix of leading ratios. In both examples
$I-C$ is a unit matrix in the sense of invertibility at the two
specified points. Hence every restricted row of moments has a unique
decomposition
\[
 R=R_{\le2}+\mathcal Dg,\qquad g\in N^3 O\langle N\rangle^{1\times d},
\]
with coefficients also allowed in the completed parameter ring.
To remove a coefficient row $r_j$ in the highest degree $j\ge3$,
subtract $\mathcal D(N^j r_j(C-I)^{-1})$. A lowered factor in the
output brings a factor $N$ from the corresponding numerator, so every
new coefficient still obeys the moment condition. In each reduction
modulo $p^a$ there are finitely many nonzero coefficients. The leading
matrix is invertible, so the decomposition is unique, even modulo $p^a$.
The decompositions at successive precisions are compatible and define
restricted series. Every coefficient
of degree $j$ in the primitive and in the remainder depends integrally
only on degrees $\ge j$ in the input. The shift intertwines
differentiation by the single-factor calculation, so
$\nabla\mathcal D=\mathcal D\nabla$ and the quotient has a well-defined
connection. For any nonempty $I$ with $|I|\le2$ the row
$Q_I=\mathcal D(N^2e_I)$ is also polynomial of degree at most two
because a lowered factor removes a denominator. In the quotient,
\[
 \nabla Q_I=-\tfrac12\Theta\log\Big(\prod_{i\in I}\Delta_i\Big)Q_I .
\]
Indeed all positive-degree terms of the raw connection on the
primitive have degree three and their differences vanish in the quotient.

Let $M_k(N)$ be the raw digit matrix just constructed, from $V'(n)$
to $V(pn+k)$. The transfer on rows is
$\mathcal T R=\sum_{k<p}R(pN+k)M_k(N)$. It preserves the moment
conditions since a lowered target factor in the unshifted output
carries a factor $N$, and a lowered source factor at $k=0$ is already
paired with $pN$. Write $H_{\rm raw}$ for the full raw connection on columns.
The matrix statements needed before reduction are
\[
\begin{aligned}
 M_{k+1}(N)&=S(pN+k)M_k(N) && (0\le k<p-1),\\
 M_0(N+1)S'(N)&=S(pN+p-1)M_{p-1}(N),\\
 \Theta M_k(N)&=H_{\rm raw}(pN+k)M_k(N)-pM_k(N)H'_{\rm raw}(N).
\end{aligned}
\]
In this display the primes denote parameter substitution, not
differentiation. To prove the shift statements, apply the ordinary
recurrence to the output of one factor and, at the carry, also to
the input. Clear the denominators, including $p(N+1)$ at the carry,
and use the two-column test. Apply the same test to the derivative
after the chain rule. Tensoring proves the identities as written,
with the central and scalar factors following directly. For the
central scalar one can simply cancel the nonzero $C_n$ at each
positive integer, then use continuity. No division by $z^N$ in a
coefficient ring is needed, since its digit factor is explicit.

In the transfer of a difference, the positive term at each $k<p-1$
now equals the negative term with opposite sign at $k+1$. The final
shift uses the second equation and the initial term is
$-g(pN)M_0(N)$. Hence these identities telescope to
\[
 \mathcal T(\mathcal Dg)=\mathcal D'\big(g(pN)M_0(N)\big).
\]
The primitive on the right is still divisible by $N^3$. Thus
$\mathcal T$ descends to the quotient. In the moment basis its matrix
$B$ satisfies
\[
 \Theta B=H B-pBH(x'),
\]
where $H$ is the quotient connection matrix in this paragraph. This follows by differentiating
the single-factor digit before multiplying the matrices and using
$\Theta x'=px'$. Equality on a single column of products alone would
not justify this step. The coefficient of degree $i$ in every digit
row of a polynomial input and in each reduced row and primitive is
in $p^{\min(i,p-2)}$. For $k>0$ this follows from the two raw outputs.
For $k=0$ use the factor $pN$ in each lowered insertion before division,
so there is no lost digit. Extra powers of $pN+k$ preserve the bound.

\subsection{Extraction of the endpoint}
Here is the precise test needed for the upper endpoint. Suppose that
at $x_*$ the row $R$ of a weighted sum is affine and
\begin{equation}\label{eq:centred-quotient}
 RB-p\sigma R\in p^2\sum_{0<|I|\le2}OQ_I .
\end{equation}
The left side denotes the reduced row. We first obtain a coarse
bound at the fixed parameter. By the preceding division estimate
the primitive in degrees $j\ge3$ has coefficient in
$p^{\min(j,p-2)}O$. The extra terms $p^2 Q_I$ give additional
primitives only in degree two. Thus the unreduced difference is
$\mathcal D(p^2N^2 f(N))$ with integral $f$.
For every primitive
$g$ occurring here,
\[
 \sum_{n=0}^{N-1}(\mathcal Dg)(n)V(n)
 =\sum_{n=0}^{N-1}\big(g(n+1)V(n+1)-g(n)V(n)\big)
 =g(N)V(N).
\]
The omitted initial term has $g(0)=0$. This gives exactly
$d_r=(pN)^2 f(N)V(N)$. The zero digit at $x_*$ gives
$V(pN)=M_0(N)V(N)$ with diagonal constant term
$J_{II}=\prod_{i\in I}(\Delta_i(x_*)/p)$, where the parentheses
in this product denote Legendre symbols. For the sharper estimate write the unreduced transferred row as
\[
 \mathcal T R=\Gamma(N)M_0(N),\quad
 \Gamma(N)=\sum_{k=0}^{p-1} R(pN+k)S(pN+k-1)\cdots S(pN).
\]
The product for $k=0$ is empty. Every denominator in $\Gamma$ is a
unit at zero in the variable $pN$, since only shifts $1,\ldots,p-1$
are involved. Thus its coefficient in positive degree $j$ lies in
$p^jO$. At $N=0$ the matrix $S(0)$ kills all input coordinates
except the unshifted one. The moment condition gives the same
assertion for $R(0)$. It follows that
\[
 \Gamma(0)=W_1(1)e_\varnothing\in pO^{1\times d}.
\]
Here $W_1(1)$ denotes the actual sum with row $R$. The divisibility
follows from the coarse bound at $m=r=1$ and the short multiplier
$p\sigma$. The argument is applied to the final weighted row once
\eqref{eq:centred-quotient} has been established. No estimate on
$\Gamma(0)$ at a generic deformation parameter is required.

By Lemma~\ref{lem:zero} and the convolution bound
\eqref{eq:gain} below with $\nu=1$, the degree-$j$ coefficient of
$\mathcal T R$ has valuation at least $1+\omega_p(j-1)$ for $j>0$.
Subtracting the affine row cannot affect degrees $j\ge3$. Integral
descending division gives the very same bound in those degrees of the
primitive. After dividing by $p^2N^2$ we have
\[
              v_p([N^i]f)\ge\omega_p(i+1)-1=w(i)
\]
for $i>0$. The additional degree-two primitives only affect the
integral constant term. The remaining task is to
establish \eqref{eq:centred-quotient}. We do this in the two different
quotients below.

\subsection{More than three factors}
Here is a version in which even the number of factors can vary.
It isolates the condition on the weight that has to be verified
separately for each example.

\begin{proposition}\label{prop:any}
Let the summand contain $t$ trinomial factors with parameters in
$\Z_p$, with $c_i,\Delta_i$ units, a factor $C_n^e$ for $e\ge0$
and $z^n$ for $z\in\Z_p^\times$. Put $q=t+e\ge1$. Use the shift
above with the central scalar raised to the $e$th power. Assume
$I-C$ is invertible at the specified parameter. Define the quotient
by primitives in $N^qO\langle N\rangle^{1\times d}$, where $d$
is the number of raw coordinates. For an integral polynomial moment
row $R$, a multiplier $\gamma\in O$ and
$1\le a\le q$ suppose that in this quotient
\[
 \mathcal T R-\gamma R
 \in p^a \sum_{\substack{|I|\le a\\q-|I|\le a}}
 O\,\mathcal D(N^ae_I).
\]
Suppose also that $\deg R<q$ and that the row $\Gamma$ just
defined satisfies $[N^j]\Gamma\in p^\nu O^{1\times d}$ for
$0\le j<\nu$, where $0\le\nu\le a$ and $a-\nu\le p-1$. For $\nu=0$ this condition is
empty. Then the difference between the prefix of length $pN$ and
$\gamma$ times the one of length $N$ is $(pN)^a f(N)V(N)$ with
\[
         v_p([N^i]f)\ge l_\nu(i)=\omega_p(i+a-\nu)-(a-\nu).
\]
Equation \eqref{eq:bound-hierarchy} holds with $s=a$, $l=l_\nu$,
$h=2$ and $P_i=T-1$. The same assertion holds for a row of arbitrary
degree if the degree-$j$ coefficients of $\gamma R$ for $j\ge q$
have valuation at least $\nu+\omega_p(j-\nu)$.
\end{proposition}

\begin{proof}
The largest denominator is $(N+1)^q$. Division by the same leading
matrix $C-I$ removes all degrees at least $q$, preserving the moment
condition. In a coordinate indexed by $I$ the denominator has exponent
at most $q-|I|$, since each lower row of a one-factor shift is $(1,0)$.
Thus the indicated smaller primitives have polynomial differences,
and $|I|\le a$ ensures the moment condition.

The coefficient of $\Gamma$ in degree $j$ has valuation at least
$\max(j,\nu)$. At degree $d\ge\nu$ of $\Gamma M_0$ a product using
this coefficient has valuation at least
\begin{equation}\label{eq:gain}
 \max(j,\nu)+\omega_p(d-j)\ge \nu+\omega_p(d-\nu).
\end{equation}
For $j\le\nu$ use monotonicity. For $j>\nu$ use the fact that the
increments of $\omega_p$ are at most one. Integral division preserves
the bound for $d\ge q$. Adding the smaller primitives and dividing by
$p^aN^a$ gives the asserted weight, whose constant value is zero
since $a-\nu\le p-1$. If $a=q$, the additional primitives can be
absorbed into the degree-$q$ division by uniqueness. Telescoping
is valid because $a>0$. Apply Theorem~\ref{thm:boundary-analytic}
with matrix weight $\omega_p$ and row weight $l_\nu$, using
\eqref{eq:compat-w} by subadditivity of $\omega_p$. The constant
matrix is diagonal with entries $\prod_{i\in I}(\Delta_i/p)$ and
therefore squares to the identity.
\end{proof}

This criterion requires no lower bound on $p$ in terms of the
dimension. For $a=q$ its hypothesis says simply that the two reduced
rows agree. For $a<q$ the extra differences can be nonzero in the
quotient. We shall need exactly this latter possibility.

\section{N6 from two rational curves}\label{sec:n6}

For $C_n z^n T_n(b_0,c)^2$ use the six moments
$(F,N,Z,N^2,NZ,Z_1Z_2)$, with $Z$ acting on just one factor.
The exact differences for one and two lowered indices are
\[
 Q_1=(2zb_0,8zb_0,-2z\Delta,8zb_0,-1-4z\Delta,0),
 \qquad Q_2=(2z,6z,0,4z,0,-1).
\]
The following two choices lead to the same summand at different points.
The letters A and B in this paragraph name curves.
\[
\begin{array}{c|c|c|c|c|c}
 &b_0&c&z&h_0&x_*\\ \hline
 \mathrm A&2-x&2&\dfrac{x}{4(1+x)(2+x)^2}&1+x&2/9\\[7pt]
 \mathrm B&1&-\dfrac{(3x-1)^4}{3(4x-1)(6x-1)^2}&
 \dfrac{3x(4x-1)(6x-1)^2}{(3x+1)^2(12x^2-1)}&1-12x^2&1/12
\end{array}
\]
In affine coordinates choose
\[
\begin{aligned}
 R_{\mathrm A}&=\left(\frac{4x}{(x+2)^2},\frac{2x(x+6)}{(x+2)^2},
                         \frac{2(x^2-4x-4)}{x+2}\right),\\
 R_{\mathrm B}&=\left(\frac{6x(36x^3-6x^2-4x+1)}{(3x+1)^2},
 \frac{6x(72x^3-18x^2-7x+3)}{(3x+1)^2},
 \frac{(18x^2-1)(6x^2-3x-1)}{(3x+1)(6x-1)}\right).
\end{aligned}
\]
We record algebraic checks to permit verification using only rational
functions. Substitute the raw derivative above into the three affine
entries. The coefficients of $NZ$ and $Z_1Z_2$, followed by the other
four entries, give
$\nabla R=\tfrac12(\Theta\log h_0)R+f_1 Q_1+f_2 Q_2$ with
\[
\begin{aligned}
 (f_1,f_2)_{\mathrm A}&=(2(x+2),2x(x^2-4x-4)/(x+2)),\\
 f_{1,\mathrm B}&=\frac{252x^4-90x^3-12x^2+9x-1}{(3x-1)(4x-1)(6x-1)},\\
 f_{2,\mathrm B}&=\frac{2x(18x^2-1)^2(6x^2-3x-1)}
 {(3x-1)(3x+1)(4x-1)(6x-1)^2}.
\end{aligned}
\]
At zero $\det(I-C)=1$ and at both distinguished points its value is
$5143824/20796875$. Substitution gives $\Delta(0)=-4,-1/3$ and
$\Delta(x_*)=-392/9^2,-392/16^2$, respectively. These data and all
required denominators are units for $p>11$.

\subsection{From the cusp to the specified points}
The angles at zero have orders dividing $8,12$ respectively, so
$a'=a^p$ there. At zero all positive digits vanish and the shifted part
of $\mathcal D$ vanishes. The zero-digit cusp estimates give
$ZB=p\epsilon Z+\gamma NZ$, $(NZ)B=p^2\epsilon NZ$ and
$(Z_1 Z_2)B=p^2Z_1Z_2$, with
$\epsilon=(\Delta(0)/p)$ and $\gamma\in p^2O$. In particular the
lower-left entry of the raw matrix is $O(N^2)$, so its contribution to
$Z$ starts only in degree three. This detail is important when higher
angular derivatives lower the degree. Now $R(0)$ is $-4Z$ or $-Z$,
and $Q_1(0)=-NZ$, $Q_2(0)=-Z_1Z_2$.

For the stacked rows $P=(R,Q_1,Q_2)^{\mathsf t}$ let $L$ be the
triangular connection just computed. Its diagonal is
$\tfrac12\Theta\log h_0,-\tfrac12\Theta\log\Delta,-\Theta\log\Delta$.
The cusp data give $P(0)B(0)=G_0P(0)$ with diagonal
$(p\epsilon,p^2\epsilon,p^2)$ and a possible $(1,2)$ entry only.
The constant term is compatible with the differential equation.
In fact $L(0)=f_1(0)E_{12}$ since $f_2(0)=0$, and the first two
diagonal entries of $G_0$ differ by a factor $p$. Solve $\Theta G=LG-pGL(x')$ formally with this constant.
The coefficient operator in each degree $j>0$ is $jI$ minus a
nilpotent left-minus-right action since the residues are nilpotent
(the raw derivative at zero is multiplication by $N$ and the
cubic moments vanish there). For clarity, over the fraction field
an equation $\Theta Y=LY-pYH(x')$ gives at degree $j>0$
\[
 jY_j-L(0)Y_j+pY_jH(0)
 =\sum_{i=1}^j\left(L_iY_{j-i}-pY_{j-i}[x^i]H(x')\right),
\]
where $Y_i=[x^i]Y$ and $L_i=[x^i]L$. The two multiplication
operators on the left commute and are nilpotent, so their difference
is nilpotent and the displayed linear operator is invertible. This
is a uniqueness argument over the fraction field, without a claim
of integrality after division by $j$. Since
$\Theta P=LP-PH$, the matrices $PB$ and $GP(x')$ satisfy this same
rectangular equation and agree at zero. Thus $PB=GP(x')$. The first diagonal entry is
$p\epsilon\sqrt{h_0/h'_0}$ with square root $1$ at zero.
The root exists in the completed ring by writing it as
$h_0^{(1-p)/2}(h_0^p/h'_0)^{1/2}$. The last factor is the unique
square root congruent to $1$ modulo $p$. At $x_*$ the entire product
squares to $1$, and its reduction is $(h_0(x_*)/p)$ by Euler's criterion.
In detail, the unique triangular solution has first diagonal entry
$g$ satisfying $\Theta\log g=\frac12\Theta\log(h_0/h'_0)$ and
$g(0)=p\epsilon$. Only this entry and the two entries to its right
are needed away from the cusp. The two off-diagonal coefficients in
the first row are recovered
from degree-two columns by minors $1+4z'\Delta'$ and $-8z'b'_0$.
Use their linear combination with coefficients $1-x/x_*,x/x_*$,
which is a unit at both points. The degree-two estimates put both
coefficients in $p^2$. All these identities specialize since expansion
at zero is injective, by clearing denominators modulo $p$ and lifting
one power at a time.

At $x_*$ the first multiplier is $p(-11/p)$ since
$\Delta(0)h_0(x_*)=-11(2/3)^2,-11(1/6)^2$ respectively.
Rescale the parameters by $(b_0,c,z)\mapsto(kb_0,k^2c,z/k^2)$
with $k=9,16$ respectively. Both triples become $(16,162,1/8800)$.
The shifted coordinate acquires the coefficient factor $k$. Multiplying
the two affine rows by $50,150$ gives $(9,28,-1960)$ and
$(31,112,-4060)$. Fourteen times the second minus twenty-nine times
the first equals $(173,756,0)$. This addition takes place in a single quotient. In detail, after
scaling let $D_k$ denote the diagonal matrix with entries $k^{-|I|}$.
The new raw column is $D_k V(n)$, so the shift is $D_k S D_k^{-1}$,
and the rows are multiplied on the right by $D_k^{-1}$. The same
conjugation holds for each digit by the single-factor uniqueness
test and the explicit factor $z^n$. At $x=x_*$ each target equals
its source in rational coordinates, and the lifted roots are
specified uniquely by the $p$th power residue. Thus both specialized
matrices for the scaled parameters are the same, independently of
the parametrization. Conjugation preserves the span of the exact
differences and the power $p^2$. Hence \eqref{eq:centred-quotient} follows for N6. Here
$J=\operatorname{diag}(1,(-2/p),1)$, giving the asserted steps.

\section{N16 and the four exact differences}\label{sec:n16}

Here put $x_*=9/7$, $B_0=(3-x)(9+x)$,
$z=x/[B_0(x+3)^4]$. Use one factor of type $A=(1-x,1)$ and two
of type $B=(B_0,9B_0)$. At $x_*$ these are the original trinomials
scaled by $-1/7,36/49,36/49$ and the powers of those scales cancel
against $z^n$. The determinant of $I-C$ is
\[
 \frac{81(x+1)(5x+9)(5x-3)^2(13x+9)^2}{(x+3)^{12}}.
\]
It is a unit at both points. The four boundary rows have a direct
description valid before specialization. Set
\[
 (Q_1,Q_2,Q_3,Q_4)=
 \big(-B_0(x+3)^2 Q_{BB}, Q_A,2(x+3)Q_B,2(x-3)(x+3)Q_{AB}\big),
\]
where $Q_I=\mathcal D(N^2e_I)$ and the subscripts inside the differences
specify the lowered factors. Thus all four primitive identities hold
on formal rows. In particular the exceptional extreme coordinates
$\varnothing,ABB$ do not occur in degree two of their primitives.

Use affine coordinates $(F,N,Z_A,Z_B)$, and put
\[
\begin{aligned}
 R_A&=\left(\frac{72x}{(x+3)^3},\frac{24x(x+9)}{(x+3)^3},
 \frac{18(x-3)(x+1)}{(x+3)^2},\frac{6(x-3)(x+9)}{x+3}\right),\\
 R_B&=\frac{(x-3)(x+1)}{(x+3)^2}
 \left(x,3x,x^2-12x-9,2(x+9)(x+3)^2\right),\\
 (D_1,D_2,D_3,D_4)&=(1,(3-x)(x+1)/3,B_0/27,(x+9)(x+1)/9).
\end{aligned}
\]
With $L_i=\frac12\Theta\log D_i$, the raw derivative gives
\[
\begin{aligned}
 \nabla Q_i&=-L_iQ_i,\\
 \nabla R_A&=6Q_2+9Q_3+\frac{12x}{x+3}Q_4,\\
 \nabla R_B&=L_2R_B+xQ_1+(x-1)(x+3)Q_2+(x-3)^2Q_3+x(x+1)Q_4.
\end{aligned}
\]
For the first line apply the formula for $\nabla Q_I$ and differentiate
the four multiplying factors. For the last two lines only terms through
degree two occur. Expand each shifted row by multiplying $z(N+1)^{|I|-1}$
by $\prod_{i\notin I}((2N+1)b_i-N\Delta_i e_i)$, where each $e_i$
in the product selects the lowered coordinate of its own factor,
and subtract $N^2 e_I$. Comparing coefficients gives the displayed
identities.

\subsection{The nine rows at the cusp}
The nine rows $F,\nabla F,\nabla^2F,R_A,R_B,Q_1,\ldots,Q_4$ form
a basis. In the ordered moment basis
\[
 F,N,Z_A,Z_B,N^2,NZ_A,NZ_B,Z_A Z_B,Z_B Z_B
\]
the last product uses distinct factors. The determinant is
$157464(x+1)(x-3)^2(5x-3)^3(13x+9)^3/(x+3)^7$.
At zero the rows become
\[
 F,N,N^2,-6Z_A-54Z_B,3Z_A-54Z_B,
 243 Z_B Z_B,-NZ_A,-6NZ_B,18Z_AZ_B .
\]
At the cusp the normalized angles have $H=1,\sqrt3,\sqrt3$ up to
sign, so every target angle is exactly the $p$th power there.
Set $\chi=(-3/p)$, $\eta=(2/p)$ and
$\ell=(p-1)\log(x_*/9)$, with the logarithm zero on roots of unity.
The zero-digit computation gives in this basis an upper triangular
block matrix of sizes $3,2,4$. Its $(1,2)$ block is zero and the
diagonal blocks at the cusp are
\[
 \begin{pmatrix}1&\ell&\ell^2/2\\0&p&p\ell\\0&0&p^2\end{pmatrix},
 \qquad p\chi I_2,\qquad p^2\operatorname{diag}(1,\chi,\chi,1).
\]
Indeed the scalar variable is $z\prod\sqrt{c_i}=9x/(x+3)^4$,
giving $\exp(\ell N)$ there. The only angular corrections to the
undifferentiated output through degree two are multiples of $NZ_i$,
and the main multiplier on each $Z_i$ is $p\chi$.

For the last two blocks the displayed equations for $R_A,R_B,Q_i$
and horizontal uniqueness give diagonal multipliers
$p\chi(1,u_2^{-1})$ and $p^2(u_1,\chi u_2,\chi u_3,u_4)$,
respectively. Here we have set
\[
 u_i=D_i^{(p-1)/2}(D_i(x')/D_i^p)^{1/2},
\]
taking the last root to be $1$ modulo $p$. Indeed the equations close on the four last rows and
then on the last six. Their residues and that of the full connection
are nilpotent, so the coefficient argument used for N6 applies.
At $x_*$ the $D_i$ are $1,64/49,32/49,128/49$ and $u_2=1$.

\subsection{The last three rows to be identified}

We detail the identification on the top three rows because a scalar
identity for the infinite series would leave the truncated transfer
undetermined. Modulo the four $Q_i$, put
\[
\begin{gathered}
 X=\frac{x^2}{(x+9)(5x+9)},\qquad
 \rho=\frac{(x+3)^2}{\sqrt{(x+9)(5x+9)}},\\
 G=(1+4X)(1-32X),\quad H_0=8X+96X^2.
\end{gathered}
\]
Use $D_X=(X/\Theta X)\Theta$. Then $F/\rho$ satisfies the operator
\[
 G D_X^3+\tfrac32(D_XG)D_X^2+
 (\tfrac12D_X^2G-H_0)D_X-\tfrac12 D_X H_0 .
\]
Here and below differentiation of a row uses $\nabla$. For an explicit
rational verification start with $v_0=F$ and take
$v_{i+1}=(X/\Theta X)(\nabla v_i-(\Theta\log\rho)v_i)$ up to $i=2$.
In the last step replace the row $N^3 e_I$ by row $I$ of
$(I-C)^{-1}((N+1)^3S(N)-N^3C)$. Multiplication of the four $v_i$ by
the operator coefficients in ascending order, followed by the inverse
of the nine-row basis, gives zero in positions one through five.
Thus the top three rows close modulo the last four, proving also
the asserted zero block throughout by horizontal uniqueness.

Use the branch at $x=w=0$ of
\[
\begin{gathered}
 X=\frac{w(1+w)(1-8w)}{(1+8w^2)^2},\qquad
 t_0=\frac{w(1+w)^3}{(1-8w)^3},\\
 \lambda=\frac{64t_0}{1+64t_0},\qquad
 A=\frac{(x+3)(1-2w)(1+4w)}{3(1+20w-8w^2)}.
\end{gathered}
\]
Put $D=\lambda(1-\lambda)\partial_\lambda$, $c=3\lambda(1-\lambda)/16$
and $T=\Theta\lambda/(\lambda(1-\lambda))$. The frame
$(1,D/2,D^2/2-c)^{\mathsf t}(F/A)$ has the connection of
$(y^2,yDy,(Dy)^2)^{\mathsf t}$ with $D^2 y=cy$.
Here is one way to check the substitution. Write $Y=\lambda(1-\lambda)/64$.
The equation of the square in $Y$ is
$D_Y^3-256Y(D_Y+1/4)(D_Y+1/2)(D_Y+3/4)$, with
$D_Y=D/(1-2\lambda)$, by differentiating the three products.
For $F/\rho$ substitute $A/\rho=(1+8w^2)/(1+20w-8w^2)$
times a function of $Y$. Starting at $(A/\rho,0,0,0)$ apply the recursion
$r_j\mapsto D_Xr_j+(D_X\log Y)r_{j-1}$, taking $r_{-1}=0$.
Combining the four rows by the operator in $X$ gives the coefficients
of the operator in $Y$ times
$G(A/\rho)(D_X\log Y)^3/(1-256Y)$, by clearing the denominators in $w$.
Only the nonsingular three-product frame is used at $\lambda=1/2$.

\section{Elliptic transport and reflection}\label{sec:reflect}
The previous section gives a symmetric square as a differential
equation. To identify the transfer on its solutions we need the
initial matrix as well. We construct the rank-two matrix first with
a symmetric lift of Frobenius, then with the lift used in the digit
calculation. Reflection will be used only where the two targets agree.

\subsection{Two normalized solutions}
Write $t=\lambda/64$, $b_n=(4n)!/((2n)!(n!)^2)$,
$h_n=4H_{4n}-2H_{2n}-2H_n$ with $H_i=\sum_{j=1}^i1/j$. The two
solutions $f=\sum b_nt^n$ and $l=f\log t+\sum b_n h_nt^n$
of $D^2y=cy$ have determinant one in the frame $(y,Dy)$, by their
coefficient recurrences and the constant Wronskian. More explicitly,
with $\theta=t\partial_t$ the equation becomes
\[
 [\theta^2-64t(\theta+1/4)(\theta+3/4)]y=0.
\]
Writing $h_0=0$ in this subsection, division of successive factorials
and subtraction of successive harmonic sums give
\[
 \frac{b_n}{b_{n-1}}=\frac{64(n-3/4)(n-1/4)}{n^2},
 \qquad h_n-h_{n-1}=\frac1{n-3/4}+\frac1{n-1/4}-\frac2n .
\]
Substituting $l$ gives the same recurrence on the logarithm and the
second equality on its constant part. In the frame $(y,Dy)$,
$D(fDl-lDf)=0$, with constant term $1$ since $D\log t=1-\lambda$.
Write $Y_y=(y,Dy)^{\mathsf t}$ and $Y=(Y_f,Y_l)$.
Take
$\lambda^*=\lambda^p/(\lambda^p+(1-\lambda)^p)$ and $t^*=\lambda^*/64$.
For the $k$th digit use
\[
 R_k(u)=\exp(L(4u)-L(2u)-2L(u))
 \frac{\prod_{i=1}^{4k}(4pu+i)}
 {\prod_{i=1}^{2k}(2pu+i)\prod_{i=1}^k(pu+i)^2}.
\]
The possible denominator $2pu+p$ cancels with $4pu+2p$.
The factorial split gives $b_{pn+k}=R_k(n)b_n$ and differentiation
gives $p h_{pn+k}R_k(n)=h_nR_k(n)+R_k'(n)$.
For the latter identity differentiate the finite difference of $L$,
which yields $L'(n)-L'(0)=p\sum_{1\le i\le pn,\ p\nmid i}1/i$.
For clarity, if $H_m^{(p)}=\sum_{1\le i\le m,\ p\nmid i}1/i$, then
$H_{pj}=H_{pj}^{(p)}+H_j/p$. The derivative of the log of the
exponential factor in $R_k$, evaluated at $n$, is
\[
 p(4H_{4pn}^{(p)}-2H_{2pn}^{(p)}-2H_{pn}^{(p)})
 =p h_{pn}-h_n .
\]
The constants from $L'(0)$ cancel. The log derivative of the finite
factor adds $p(h_{pn+k}-h_{pn})$. This computation is at nonnegative
integers in $\Q_p$. It does not require $R_k(n)$ to be a unit.

\subsection{The horizontal matrix}
With $u=t^*\partial_{t^*}$ use the operator
$\sum_{k<p}t^k R_k(u)\exp(\log(t^p/t^*)u)$, keeping the coefficients
fixed, and for its second row insert $(1-\lambda)(pu+k)$.
Reducing via the elliptic equation gives a matrix $B_p$ sending the
target solution columns to those of $f,p l$. This follows termwise
also on the logarithm. Indeed applying a symbol $P(u)$ to
$(t^*)^n\log t^*$ gives
$(t^*)^n(P(n)\log t^*+P'(n))$.
The derivative of the exponential adds $\log(t^p/t^*)$, giving
$p\log t$ in total. The remaining derivative is exactly the harmonic
identity above. In the second row the derivative of $pu+k$ contributes
$p$, as required for the derivative of the logarithm. In particular
\[
 B_p(\lambda)Y(\lambda^*)=Y(\lambda)\operatorname{diag}(1,p),
 \qquad\det B_p=p.
\]
Use the logarithm which is zero on roots of unity to interpret constant
terms in log ratios. Since $t^p/t^*=64^{1-p}(\lambda^p+(1-\lambda)^p)$
is a principal unit, all positive symbol degrees vanish modulo $p$.
As $R_k(0)=b_k$ the first row modulo $p$ is $(h_p^\circ,0)$ with
$h_p^\circ=\sum_{k<p}b_k t^k$.

Let $\mathcal A(\lambda)=\left(\begin{smallmatrix}0&1\\c&0\end{smallmatrix}\right)$.
Differentiating the matrix identity at the cusp, using
$D\lambda^*=p\lambda^*(1-\lambda^*)$, gives
\[
     D B_p=\mathcal A(\lambda)B_p-pB_p\mathcal A(\lambda^*).
\]

\subsection{Removing the possible pole at the second cusp}
The symbol initially uses $(1-\lambda^*)^{-1}$ to express $u$ in
terms of the target derivative $D$. We show that the resulting matrix
can nevertheless be reflected. Initially $B_p$ belongs to
the completed Laurent ring in $z_1=1-\lambda$. It converges also on
$p^{-\epsilon}\le |z_1|_p\le1$ for small $\epsilon>0$.
Here are explicit bounds. The estimate for $L$ proved in
Section~\ref{sec:sharp} below uses only elementary factorial estimates.
It gives valuation at least $13j/20$ in total degree $j$ after
exponentiation. The finite factors of $R_k$ preserve this bound after
the indicated cancellation. In the annular norm
$\lambda^p+z_1^p\in 1+p\Z_p[z_1]$ has norm one and inverse of norm
one. Translation costs no precision in this bound since
$j-v_p(j!)\ge9j/10$. We have
$|(1-\lambda^*)^{-1}|_p\le p^{p\epsilon}$.
The target derivative $D$ preserves the Laurent norm in $1-\lambda^*$
on the corresponding annulus, since it is the negative of the Euler
derivative there multiplied by $\lambda^*$. The entries of the
target connection also have norm at most one. Hence the reduction of
$u^j$ costs at most $p^{p\epsilon j}$. Taking $\epsilon=1/(4p)$
leaves geometric decay. The differential equation and determinant
identity hold throughout the completed Laurent ring. Indeed expansion
at $\lambda=0$ is injective on it, as is seen by clearing powers of
$1-\lambda$ modulo $p^a$ for each $a$.
In the reflected coordinate negate the second entry by $J_0=\operatorname{diag}(1,-1)$.
Write the fundamental matrix at $z_1=0$ as
$U(z_1)(I+K\log z_1)$, with $K_{12}=1$ the only nonzero entry.
Both $U$ and its inverse converge on $|z_1|_p<1$ since the
$b_n$ are integral, the denominators of the harmonic sums lose
at most $\lfloor\log_p(4n)\rfloor$ digits for $n>0$, and $\det U=1$. On the overlap let $z_1^*=1-\lambda^*$ and
\[
 C_*=U(z_1)^{-1}J_0 B_p(1-z_1)J_0 U(z_1^*)
      (I+K\log(z_1^*/z_1^p)).
\]
To see the role of the last factor, let $C_1$ be the product
preceding it and $\partial=z_1\partial_{z_1}$. Reflection takes
$D$ to $-D$ and $J_0\mathcal A J_0=-\mathcal A$. The horizontal
equation and the fundamental matrix therefore give
\[
 \partial C_1=K C_1-C_1 K\,\partial\log z_1^*.
\]
As $K^2=0$ and $\partial\log(z_1^*/z_1^p)=\partial\log z_1^*-p$,
differentiating the final factor gives
$\partial C_*=K C_*-p C_* K$.
Since left multiplication by $K$ minus right multiplication by $pK$
is nilpotent, every nonconstant Laurent coefficient vanishes.
Indeed for a Laurent index $j\ne0$ the operator $jI$ minus this
nilpotent is invertible over $\Q_p$. The ratio
$z_1^*/z_1^p=(\lambda^p+z_1^p)^{-1}$ is a principal unit through
$z_1=0$. Undoing the analytic factors now gives no negative powers
on the overlap $p^{-\epsilon}<|z_1|_p<1$, by uniqueness of Laurent
coefficients. Hence $B_p$
is restricted in $\lambda$.

\subsection{Determining the sign}
The ratio $J_0 B_p(1-\lambda)J_0 B_p(\lambda)^{-1}$ is a horizontal
endomorphism because the lift commutes with reflection. In the solution
basis it commutes with $K$. To verify this directly, write
$Y=U_0(I+K\log\lambda)$ at zero with $U_0$ analytic. Conjugating
the endomorphism by $U_0$ yields a matrix $C$ satisfying
$\lambda\partial_\lambda C=KC-CK$. The same nilpotence argument
kills every positive coefficient, and the constant must commute
with $K$. The centralizer is $aI+bK$ by entrywise multiplication.
Its upper-right entry in the original basis is $bf^2$. If $b\ne0$,
$f^2$ is restricted. But modulo $p$,
$f=(\sum_{k<p}b_kt^k)f^p$ by the factorial split, with the factor
of degree $\lfloor p/4\rfloor>0$. Squaring and cancelling $f^2$
would give $(h_p^\circ)^2(f^2)^{p-1}=1$ in $\mathbb F_p[t]$,
impossible by degree. Indeed $v_p(b_k)=\lfloor4k/p\rfloor-
\lfloor2k/p\rfloor$ for $0\le k<p$ and $p\ge11$. Hence $b=0$ and $a=\pm1$ by determinants.
At $\lambda=1$, the truncated factor reduces to
$\sum_j(-1)^j\binom{q}j\binom{q+j}j=(-1)^q$,
$q=\lfloor p/4\rfloor$. To compute this, use
$b_j/64^j=(1/4)_j(3/4)_j/(j!)^2$ with
$(a)_j=\prod_{i=0}^{j-1}(a+i)$. Modulo $p$ the two upper parameters
are $-q,q+1$ in one order or the other. The sum is
$\sum_{j=0}^q\binom q{q-j}\binom{-q-1}{j}=\binom{-1}{q}$.
The reflected first entry at zero therefore gives
$a=(-1)^q=(-2/p)$, the last identity following from the four odd
residue classes modulo $8$.
At $\lambda=1/2$ the matrix is diagonal or anti-diagonal according
to this sign. The middle entry of its symmetric square has multiplier
$p(-2/p)$ in either case.
In detail, write the midpoint matrix as
$\left(\begin{smallmatrix}a_0&b_0\\ c_0&d_0\end{smallmatrix}\right)$.
The middle product transforms by the row
$(a_0c_0,a_0d_0+b_0c_0,b_0d_0)$.
For a diagonal matrix its central entry is $\det B_p=p$.
For an anti-diagonal matrix it is $-\det B_p=-p$.

\subsection{Changing the lift and specializing}
For the actual target $t'=t(x')$ the same operator uses $t'$ in
place of $t^*$. The ratio $t^p/t'$ is a principal unit after removing
the cusp factor. The elliptic matrix at zero is
$\left(\begin{smallmatrix}1&2\ell\\0&p\end{smallmatrix}\right)$
since $t=x^2/81+O(x^3)$. The top quotient changes at zero to the
product frame by $\operatorname{diag}(1,1/4,1/8)$. Conjugation of its
three-by-three cusp matrix gives exactly the symmetric square of this
elliptic matrix. Explicitly, at the cusp $T=2$ and $\Theta T=0$,
so $D$ on rows is $T^{-1}\nabla$. If $P_0=\operatorname{diag}(1,1/4,1/8)$
and $B_{\rm top}(0)$ is the first diagonal block found in
Section~\ref{sec:n16}, then
\[
 P_0 B_{\rm top}(0)P_0^{-1}
 =\begin{pmatrix}1&4\ell&4\ell^2\\0&p&2p\ell\\0&0&p^2\end{pmatrix}
 =\operatorname{Sym}^2
  \begin{pmatrix}1&2\ell\\0&p\end{pmatrix}.
\]
Both matrices satisfy the horizontal equation for the product frame
with source and target connection coefficients $T\mathcal A$ and
$pT(x')\mathcal A(\lambda')$ before taking symmetric squares.
The residue is nilpotent at zero. Horizontal uniqueness identifies
the two transports as formal matrices.

To specialize, clear the equation of the branch as a quadratic in $x$.
Writing $W(w)=w(1+w)(1-8w)/(1+8w^2)^2$, this equation is
\[
     (1-5W)x^2-54Wx-81W=0.
\]
Its discriminant is $324W(1+4W)$, with
\[
   1+4W=\left(\frac{1+2w-8w^2}{1+8w^2}\right)^2 .
\]
The simple zero of $W$ at $0$ makes this discriminant a nonsquare
even over $\overline{\mathbb F}_p(w)$. The cleared coefficients
are relatively prime for $p>7$ since $1+8w^2$ is nonzero at
$0,-1,1/8$. Thus reduction is geometrically integral
and expansion at the smooth cusp is injective modulo $p$, hence in the
completion by successive division. More explicitly, at the cusp
$W'(0)=1$ so the formal parameter is $x$, and the expansion on the
integral curve is injective since $x$ remains transcendental. Localize
at the cusp and the following two marked points over $x_*$, and then
complete $p$-adically. The two marked values of $w$ are
$w=-11/2\pm9\sqrt6/4$. Substitution gives
\[
 \lambda=1/2,\qquad T=\pm7\sqrt6/8,\qquad A=25/21,\qquad
 \Theta\log A=3/80.
\]
The denominators of $X(w),t_0,\lambda,A$, the derivative $dX/dw$
and $T$ are units there and at the cusp after cancelling the common
zero in $T$. This is checked by reducing modulo $8w^2+88w-1$ at
the two points. For example $X(x_*)=1/96$, and on these two roots
\[
 \Theta w=\frac{x(dX/dx)}{dW/dw},\qquad
 T=\frac{7w}{18}+\frac{77}{36}.
\]
The following are the norms in $\Q(\sqrt6)$, computed by substituting
$w^2=1/8-11w$.
\[
\begin{array}{c|rrrr}
 u&1+w&1-8w&1+8w^2&1+64t_0\\ \hline
 \operatorname{Norm}(u)&-81/8&81&972&4\\[2pt]
 u&1-2w&1+4w&1+20w-8w^2&dW/dw\\ \hline
 \operatorname{Norm}(u)&45/2&-45&-1458&25/34992
\end{array}
\]
All factors are one at the cusp. In the localized ring $w/x^2$ is
a unit by $W=X$, so $t/x^2$ is also a unit and
$t^p/t'=(x_*)^{2(p-1)}(t/x^2)^p/(t'/x'^2)$ is indeed a principal
unit. Since $dW/dw$ is a unit, the equation $W(w')=X(x')$
has a unique solution congruent to $w^p$ in the completion.
The lift at the cusp is the formal branch evaluated at $x'$.
The injectivity just proved extends the formal matrix identity to
this ring. At the marked points $\sqrt6$ lies in an unramified
extension of degree at most two. Hensel lifting $w^p$ above $x'$ therefore sends either point to
its Frobenius conjugate. The target and symmetric lifts agree there
since $\lambda'=1/2$. In the nine-row basis one has at $x_*$
\[
 39F+140N=\frac{111}{35}F-\frac{592}{7}\nabla F+
             \frac{650}{21}R_A+\frac{25}{12}R_B.
\]
The first two terms are $-592 A T/7$ times the derivative of $F/A$
in the $D$ direction. Their multiplier is
$p(-2/p)(6/p)=p\chi$ because $T$ changes by $(6/p)$.
Indeed the derivative is the middle coordinate multiplied by $2$.
Writing the source as $-592AT/7$ times this derivative and comparing
with the target introduces the ratio $AT/(A'T')=(6/p)$.
The last two terms have the same multiplier modulo the four $Q_i$.
The four rows $F,\nabla F,R_A,R_B$ are affine and independent
modulo $p$ since the determinant of the full basis is a unit.
They therefore span the four-dimensional affine subspace modulo $p$.
A linear combination of the four $Q_i$ having zero quadratic part
modulo $p$ would lie in this subspace. Independence of the full basis
forces all coefficients of that combination to vanish. Thus the matrix
of degree-two parts of the $Q_i$ has a unit four-rowed minor. The degree-two column bound now gives
\eqref{eq:centred-quotient}. The raw endpoint characters are generated
by $(-192/p)=\chi$ and $(-600/p)=\chi\eta$.
Their squares are one, and both are one for $p\equiv1,7\pmod{24}$.
We have thus obtained both endpoint identities, with precision
$w(i)$ in degree $i$ by the argument of Section~\ref{sec:quot}.

\section{Precision and exact orders}\label{sec:sharp}
The transfer gives a stronger bound than a fixed truncation of
the Taylor precision. We first finish the large-degree estimate used
in the annular argument, then compare it to the weight for the sums.

\subsection{A sharper estimate at large orders}

In the binomial interpolation, the summand of index $u$ in $L$ has degree at most $u+1$
and valuation at least $3(u+1)/4$. For $u=1$ use the harmonic sum
modulo $p$. For $2\le u\le p-2$ that same argument gives $u+1$.
For $u=p-1$ use $p-2\ge3p/4$. For $u\ge p$ use
$2\lfloor\log_p(u+1)\rfloor\le(u-3)/4$, checked at $p$ and
each subsequent jump. Exponentiation costs at most $i/10$ in
total degree $i$ because $p\ge11$ and the logarithm has no constant
term. The finite factors and angular translation have at least this
precision, so prior to division the bound is $13i/20$.
This is the estimate used in the analytic continuation of
Section~\ref{sec:reflect}.

The specialized zero-digit calculation gives the stronger matrix
weight $\omega_p$ and row weight $w$. Indeed
$w(a)+\omega_p(b)\ge w(a+b)$ by subadditivity of $\omega_p$.
Section~\ref{sec:jets} uses $w$ for the matrix weight and
$l$ for the row weight. Here we take them to be
$\omega_p$ and $\omega_p(\,\cdot\,+1)-1$, respectively.
For all $k$ we have
\[
 w(k)\ge\max\{\min(k,p-2),\lceil k/2\rceil\},
\]
since $w(k)=k$ through $p-2$ and
$w(k)\ge (k+1)(p-2)/(p-1)-1$.
In particular at $k=p-2$ the exponent is two larger than that from
$\max\{\min(k,p-4),\lceil k/2\rceil\}$.
Both endpoint matrices have $J^h=I$ with the indicated choices of
$h$. Taking $P_i=T-1$ in \eqref{eq:stabilize} now completes the
proof of Theorem~\ref{thm:double-family}.

\subsection{Exact orders from finitely many residues}

The following entries are $C_{k,r}(1)\bmod p$ for $1\le r\le h$,
in order. A dash means that a seed was not needed.
\[
\begin{array}{c|rr|cccc}
 &p&h&k=1&k=2&k=3&k=4\\ \hline
 \mathrm{N16}&11&2&(10,10)&(7,9)&-&-\\
 \mathrm{N6}&13&2&(1,7)&(5,1)&-&-\\
 \mathrm{N6}&17&1&3&5&7&2\\
 \mathrm{N16}&31&1&17&4&4&-
\end{array}
\]
Each listed order is sharp at every height $r\ge1$ by
Theorem~\ref{thm:boundary-analytic}. For example, at $p=11$ for N16,
$v_{11}(d_{r+4}-(11^4+11^6)d_{r+2}+11^{10}d_r)=4r+10$
for all $r\ge1$. At $p=13$ for N6 the same equality holds with $13$.
Sharpness depends on the prime and order.

\subsection{Which multipliers attain the exponent?}
The first residue for $m=1$ answers only one part of the sharpness
question. A digit calculation reduces the problem for all multipliers
to finitely many small ones. Write $a_j$ for the unweighted term
of N6 or N16, including its base to the power $j$. Thus $a_0=1$
and $a_j=V_\varnothing(j)$ in the corresponding raw column.

\begin{theorem}\label{thm:lastdigit}
Fix either family and one of the steps $h$ in Theorem~\ref{thm:double-family}.
For $m\ge1$ write
\[
 m=p^\alpha(d_0+d_1p+\cdots+d_lp^l),
 \qquad 1\le d_0<p,\quad 0\le d_i<p .
\]
Set $u=r+\alpha$. If $u=1$, put $u_0=1$. If $u\ge2$, take
$u_0\in\{2,\ldots,h+1\}$ congruent to $u$ modulo $h$.
Then for every $k\ge0$,
\[
 C_{k,r}(m)\equiv
 C_{k,u_0}(d_0)\prod_{\nu=1}^{l}a_{d_\nu}\pmod p .
\]
If $w(k+1)>w(k)$, one can always use the representative
$1\le u_0\le h$ congruent to $u$. In particular this holds when
$k<p-2$.
\end{theorem}

\begin{proof}
First $C_{k,r}(p^\alpha n)=C_{k,r+\alpha}(n)$ exactly, since both
the cutoff and the normalization change by the indicated height shift.
For $n=m/p^\alpha$, repeated use of the zero digit gives
\[
 V(p^{u-1}n)\equiv J^{u-1}V(n)\pmod p .
\]
The row $g_k$ from the proof of Theorem~\ref{thm:boundary-analytic}
is integral and restricted. Thus $g_k(p^{u-1}n)$ modulo $p$ depends
only on the argument modulo $p$, which is $d_0$ at $u=1$ and zero
at $u\ge2$. If $w(k+1)>w(k)$ then every positive coefficient of
$g_k$ is divisible by $p$ and the two cases agree.

Now take $1\le j<p$ and $\epsilon\in\{0,1\}$. For the Laurent
polynomial $P(v)=v+b+c/v$ over $\mathbb F_p$,
\[
 T_{pn+j-\epsilon}(b,c)
 =[v^0]P(v^p)^n P(v)^{j-\epsilon}
 \equiv T_n(b,c)T_{j-\epsilon}(b,c)\pmod p.
\]
Only exponent zero in the second factor is divisible by $p$.
The same calculation with $j=\epsilon=0$ works on the unshifted
coordinate. Apply it to every factor, including $C_n=T_n(2,1)$
in N6. Since the base is rational and a $p$-adic unit, this gives
\[
 V(n)\equiv V(d_0)a_{\lfloor n/p\rfloor}
       \equiv V(d_0)\prod_{\nu=1}^l a_{d_\nu}\pmod p.
\]
Finally $C_{k,u}(n)=g_k(p^{u-1}n)V(p^{u-1}n)$ and $J^h=I$.
Substitution proves the formula.
\end{proof}

Let $Z$ be the set of digits $j$ with $a_j\equiv0\bmod p$, and
$D_i$ the nonzero digits $j$ for which $C_{k,i}(j)\equiv0\bmod p$.
In the following table $[a,b]$ denotes the integers from $a$ to $b$.
The last column is omitted for step one.
\[
\begin{array}{c|ccc|ccc}
 &p&h&k&Z&D_1&D_2\\ \hline
 \mathrm{N16}&11&2&1&\{5\}&\varnothing&\{9\}\\
 \mathrm{N6}&13&2&1&[6,12]&[7,12]&[7,12]\\
 \mathrm{N6}&17&1&2&\{4\}\cup[9,16]&\{5\}\cup[9,16]&-\\
 \mathrm{N16}&31&1&2&\{8,22\}&\{19,24\}&-
\end{array}
\]
These finite sets give an exact criterion for equality in the valuation
bound. The lowest nonzero digit must avoid $D_{u_0}$, and all digits
above it must avoid $Z$. For example at $p=13$ the lowest nonzero
digit may equal $6$, although no higher digit may equal $6$.
Among $1\le m<p^L$ the number of sharp multipliers at fixed $r$ is
\[
  \sum_{\alpha=0}^{L-1}
  (p-1-|D_{u_0}|)(p-|Z|)^{L-1-\alpha},
  \qquad u_0\equiv r+\alpha\pmod h,\quad 1\le u_0\le h.
\]
Indeed the higher digits can be chosen independently, including
leading zeros. In the last three rows of the table the counts are
$6(6^L-1)/5$, $8^L-1$ and $29^L-1$, respectively.

\subsection{Arbitrary precision by a finite recursion}
For any fixed precision the same argument gives a finite procedure
even when the first residue vanishes. In the next result the matrices
are those of the specialized raw column, after descent to $\Z_p$.

\begin{corollary}\label{cor:automaton12}
Fix $k\ge0$ and $b\ge1$. One finite automaton computes
$C_{k,r}(m)\bmod p^b$ from the base-$p$ digits of $m$ followed by
$r-1$ zeros, read from left to right. At most $p^{b(d+1)}$ states
suffice, where $d$ is the dimension of the raw column. Moreover
\[
 C_{k,r+h}(m)\equiv C_{k,r}(m)\pmod {p^b}
 \quad\text{if}\quad
 v_p(m)+r-1+w(k+1)-w(k)\ge b .
\]
\end{corollary}

\begin{proof}
The state is the residue of $(n,V(n))$ modulo $p^b$, starting at
$(0,V(0))$ with just the unshifted coordinate equal to one.
For a digit $j$ the transition is
\[
 (n,v)\longmapsto(pn+j,M_j(n)v)\pmod {p^b}.
\]
It is well-defined since restricted integral functions preserve
congruences. At $n=0$ the formula for $j>0$ follows by evaluating
the two binomial symbols on $P_0=1$, dividing the derivative by
$j$. The zero digit fixes the initial state since $J$ fixes the
unshifted coordinate. The final index is $N=mp^{r-1}$, so the output
is $g_k(n)v\bmod p^b$. The count bounds the size of the entire state
space, including unreachable states. The assertion about heights follows
from \eqref{eq:stabilize}. This result does not assert that the large
state space is the most efficient way to compute the residues.
\end{proof}

\subsection{An exceptional height for N16}
At $p=17$ in N16 use $m=1$, $h=2$. The first difference has
an unusually large valuation at its second height. More precisely,
\begin{equation}\label{eq:parity}
 v_{17}(d_{r+2}-17^4d_r)=3r+4+
 \begin{cases}0&r\text{ odd},\\3&r=2,\\2&r\ge4\text{ even}.\end{cases}
\end{equation}
The following three initial values at $p=17$ suffice.
\[
 C_{1,1}(1)\equiv8\pmod p,\qquad
 C_{1,2}(1)\equiv2p^3\pmod {p^4},\qquad
 C_{2,2}(1)\equiv13\pmod p.
\]
For clarity compute $W_a(1)$ for $0\le a\le6$ modulo $17^{19}$
and put $d_a=W_a(1)+17W_{a-1}(1)$. The required numerators are
\[
 d_3-p^4d_1,\qquad d_4-p^4d_2,\qquad
 d_6-(p^4+p^6)d_4+p^{10}d_2 .
\]
Divide by $p^7,p^{10},p^{18}$ respectively. Five guard digits
suffice since $17^5<17^6-1<17^6$. By the exact recursion in
Theorem~\ref{thm:double-family},
\[
 C_{1,4}(1)=C_{1,2}(1)+p^2 C_{2,2}(1)\equiv13p^2\pmod{p^3}.
\]
Further even shifts change this by a multiple of $p^4$.
All odd shifts preserve the nonzero residue modulo $p$. This proves
\eqref{eq:parity}, including the exceptional height.

\subsection{A real sign at every height}
The previous example separates excess divisibility from exact
vanishing. In fact both families have a definite sign after any
number of the prescribed differences.

\begin{proposition}\label{prop:sign}
Under the hypotheses of Theorem~\ref{thm:double-family}, for every
$m,r\ge1$ and $k\ge0$ one has
\[
                  (-1)^{k+1}\sigma (L_kd)_r(m)>0
                      \qquad\text{over }\mathbb R.
\]
\end{proposition}
\begin{proof}
We derive bounds for all prefixes from the moments of one real
variable. For a single trinomial factor with $0<b\le 2\sqrt c$
put $M=b+2\sqrt c$, $\lambda=b/M$ and $t_j=T_j(b,c)/M^j$.
This includes $C_j=T_j(2,1)$ and all factors in the two sums.
The constant term on the circle of radius $\sqrt c$ gives
\[
 t_j=\frac1{2\pi}\int_0^{2\pi}
          (\lambda+(1-\lambda)\cos\theta)^j\,d\theta .
\]
In particular $t_j>0$ by the binomial formula and $0<\lambda\le1/2$.
For even $j$, write $R=t_{j+1}/t_j$. The integrand base has absolute
value at most one, so $0<R\le1$, and Cauchy--Schwarz gives
$R^2\le t_{j+2}/t_j$. The three-term recurrence gives
\[
 (j+2)t_{j+2}=(2j+3)\lambda t_{j+1}+(j+1)(1-2\lambda)t_j .
\]
Thus $P(R)\le0$ for $P(X)=(j+2)X^2-(2j+3)\lambda X
-(j+1)(1-2\lambda)$. Since $P(1)=1-\lambda$, subtraction gives
\[
 1-R\ge\frac{1-\lambda}{2j+4-(2j+3)\lambda}
       =\frac1{2j+4+\lambda/(1-\lambda)}
       \ge\frac1{2j+5}.
\]
Use this estimate back in the recurrence to obtain
\[
 \frac{t_{j+2}}{t_j}
 \le 1-\frac{1-2\lambda/(2j+5)}{j+2}
 \le 1-\frac{8}{9(j+2)}\quad(j\ge2,\ j\text{ even}).
\]
Also $t_2=\lambda^2+(1-\lambda)^2/2\le1/2$ by convexity.

Write $B_j$ for the product of the three normalized moments.
For $x=1/(j+2)\le1/4$, one has
$(1-8x/9)^3\le1-2x$ by expansion, since
$8/3-64x/27>2$. Multiplication of the three estimates therefore gives
\[
 B_{2m}\le\frac1{8m},\qquad
 B_{2m+1}\le\left(1-\frac1{4m+5}\right)^3B_{2m}
       \qquad(m\ge1).
\]
Indeed the even ratios are bounded by $m/(m+1)$ and $B_2\le1/8$.
The absolute summand at index $j$ is $(aj+b_*)\rho^j B_j$,
where $\rho$ is the product of the three $M$'s divided by the
absolute denominator base. In N6, $\rho<81/100$ since
$16+2\sqrt{162}<42$. In N16, $\rho<23/25$ since
$24+2\sqrt{294}<117/2$.

Let $S_n$ be the sum through index $n-1$. For N6 all terms are
positive, the first is $173$ and the next is less than $55$. In
each pair $2m,2m+1$, $m\ge1$, both weights are at most $2441m$.
As $\rho^2<33/50$, this gives
\[
 170<S_n\le 173+55+\frac{2\cdot2441}{8}
                  \frac{33}{17}<1500.
\]
For N16 the signs alternate. The first pair sums to
$39-179\cdot2\cdot24^2/60000>35$. In each later pair the ratio
of the absolute odd term to the even term is less than
\[
 \frac{23}{25}\left(1+\frac1{2m}\right)
                   \left(1-\frac1{4m+5}\right)^3<1 .
\]
For $m=1$ substitute directly. For $m\ge2$ use
$(1+1/(4m+4))^3\ge1+3/(4m+4)\ge1+1/(2m)$.
Each pair is positive, and a prefix ending at an even term also
exceeds $35$. Dropping all negative terms and using $\rho^2<17/20$
yields
\[
 35<S_n\le39+\frac{319}{8}\frac{17}{3}<300 .
\]
Thus $A<S_n<B$ for every $n\ge1$ with $(A,B)=(170,1500)$ in
N6 and $(35,300)$ in N16.

Put $Y_r=-\sigma d_r/p$. Then $A-B/p<Y_r<B+B/p$ and
\[
 \frac{(-1)^{k+1}\sigma(L_kd)_r}{p^{D_k+1}}
   =\left(\prod_{i<k}(1-\lambda_i E^h)Y\right)_r,
 \qquad \lambda_i=p^{-h(2+i)}.
\]
The total absolute
coefficient weight outside the constant term is bounded by
\[
 \prod_{i<k}(1+\lambda_i)-1
 \le \frac{\sum_{i\ge0}\lambda_i}{1-\sum_{i\ge0}\lambda_i}
 =\frac1{p^h(p^h-1)-1}\le\frac1{109}.
\]
The inequality follows by bounding the elementary symmetric sums
by powers of the sum. Since $p\ge11$, the right side of the
preceding product identity is greater than
$A-B/11-(12B/11)/109>0$.
\end{proof}

\subsection{Eventual exact slopes at every order}
We next use this real inequality to control a possible degeneracy
of the $p$-adic series. This gives information even when the
initial residue vanishes.

\begin{theorem}\label{thm:slope}
Fix a prime and step allowed in Theorem~\ref{thm:double-family},
$m\ge1$, $k\ge0$ and a residue class $b\bmod h$ of the height.
There exist integers $j_b\ge k$ and $c_b$ such that, for all
sufficiently large $r\equiv b\bmod h$,
\[
             v_p((L_kd)_r(m))=(2+j_b)r+c_b .
\]
The integer $j_b$ is the first index $j\ge k$ for which
$a_j J^{b-1}U(m)V(m)\ne0$, in the notation of
Section~\ref{sec:jets}. In particular, for every fixed $m,b$
infinitely many of these projected Taylor coefficients are nonzero.
\end{theorem}
\begin{proof}
The constant matrix $J$ satisfies $J^h=I$. Use the change of frame
in Section~\ref{sec:jets} with $s=2$, writing
$a_j=[X^j](fU^{-1})$. For $r\equiv b\bmod h$ this gives
\begin{align*}
 (L_kd)_r(m)&=p^{D_k}(pN)^2 F_{k,b}(N),\qquad N=mp^{r-1},\\
 F_{k,b}(X)&=\sum_{j\ge k} X^j A_j,\qquad
 A_j=\left(\prod_{i<k}(p^{h(j-i)}-1)\right)
          a_j J^{b-1}U(m)V(m).
\end{align*}
All factors in the product are units. The coefficients are integral
and tend to zero.

If $F_{k,b}$ were identically zero, these rational differences
would vanish at every height in the specified class, contradicting
Proposition~\ref{prop:sign}. Moreover $v_p(A_j)\ge w(j)$ since
$fU^{-1}$ has row weight $w$ and each displayed product is a unit.

Let $j_b$ be its first nonzero index and $v=v_p(A_{j_b})$.
As soon as $v_p(N)>v$, each higher term has strictly larger valuation
than the leading term, so
\[
 v_p((L_kd)_r(m))
 = (2+j_b)r+D_k+(2+j_b)v_p(m)-j_b+v .
\]
This proves the theorem. The existence of the index at every $k$
gives the last assertion.
\end{proof}
The proof gives a sufficient threshold once the leading coefficient
is known. It does not determine $j_b$ from a finite list of zero
residues. More generally the same argument works for an integral
matrix recurrence with $J^h=I$ and $s>0$ whenever its errors belong
to a number field and have a finite nonzero limit in one archimedean
embedding. The slope then has the form $s+j_b$.

\subsection{Bounding the first index by one rational evaluation}
The preceding proof gives a useful stopping rule for the search
for a leading term. Fix $k,m,b$ as above. Choose any $r\equiv b\bmod h$
such that $T=v_p(N)>0$ with $N=mp^{r-1}$ and set
\[
 e=v_p((L_kd)_r)-D_k-2-2T,\qquad
 B_*=\max\{j\ge k:jT+w(j)\le e\}.
\]
This uses a valuation of a nonzero rational number by
Proposition~\ref{prop:sign}. Since $e=v_p(F_{k,b}(N))$,
at least one term of the series has valuation at most $e$ there.
Thus the maximum is well defined and $k\le j_b\le B_*$. In
particular $B_*=k$ certifies the leading index even when the first
normalized residue is zero. If $B_*=k$, the leading coefficient
has valuation $e-kT$ because all later terms at $N$ have strictly
larger valuation.

Strassmann's argument gives at most $B_*-k$ nonzero roots of $F_{k,b}$ in
$p^T\mathcal O_{\mathbb C_p}$ counted with multiplicity,
where $\mathbb C_p$ is the completion of an algebraic closure of
$\Q_p$. Indeed for $F_{k,b}(p^T X)$ the last index of a coefficient
of maximal absolute value is at most $B_*$. Division by $X-z$
for a root with $|z|_p\le1$ decreases this last index by one.
To see this, if the coefficients are $c_i$, those of the quotient
are $\sum_{l\ge0}c_{i+1+l}z^l$. At the index immediately before
the last maximum the first summand strictly dominates, and all
later coefficients are smaller. If the maximum occurs last at
index zero, no root in the unit disc is possible. At least $k$
of the possible roots are already accounted for at zero.

\subsection{A zero criterion from two adjacent orders}
The next order can turn a lower bound into an exact description
of an entire progression. We keep $p,h,k,m,r$ fixed, with $b$ the
class of $r$ modulo $h$. Put
\[
 N=mp^{r-1},\quad T=v_p(N),\quad
 \Delta_i=w(i+1)-w(i),\qquad
 \delta=Np^{\Delta_k}C_{k+1,r}(m).
\]
Here $T$ may be zero. We abbreviate $C_{i,l}(m)$ to $C_{i,l}$.
By Theorem~\ref{thm:double-family},
$\delta=C_{k,r+h}-C_{k,r}$, and $\delta\ne0$ by
Proposition~\ref{prop:sign} at order $k+1$. Define the analytic
function
\[
 G(Y)=\frac{F_{k,b}(NY)}{N^k p^{w(k)}Y^k}.
\]
The series starts in degree at least $k$ before cancellation, so
$G$ is well defined also at zero.

\begin{theorem}\label{thm:twoseeds}
Suppose that
\[
 v_p(C_{k+1,r})<T+\Delta_{k+1}.
\]
If $v_p(C_{k,r})<v_p(\delta)$, then $v_p(G(Y))=v_p(C_{k,r})$
for every $Y\in\Z_p$. Otherwise there is a unique simple zero
$u\in\Z_p$ of $G$ in this disc and
\begin{align*}
 u&\equiv 1+C_{k,r}/\delta\pmod {p^{1+v_p(C_{k,r}/\delta)}},\\
 v_p(G(Y))&=v_p(\delta)+v_p(Y-u)\qquad(Y\in\Z_p).
\end{align*}
In both cases $G(p^{hl})=C_{k,r+hl}$ for every integer $l\ge0$.
The leading index in Theorem~\ref{thm:slope} equals $k$ unless
the second case holds with $u=0$, when it equals $k+1$.
\end{theorem}
\begin{proof}
Write $G(Y)=\sum_{j\ge0}g_jY^j$. The formula for $F_{k,b}$
and the normalization give
\[
 G(p^{hl})=C_{k,r+hl},\qquad v_p(g_j)\ge jT+w(k+j)-w(k).
\]
In particular $G(p^h)-G(1)=\delta$. For $j\ge2$ the latter
bound is at least $2T+\Delta_k+\Delta_{k+1}$, strictly greater
than $T+\Delta_k+v_p(C_{k+1,r})=v_p(\delta)$. Hence
$(p^h-1)g_1/\delta\equiv1\bmod p$ and $g_1/\delta\equiv-1\bmod p$.
It follows that
\[
 G(Y)=C_{k,r}+\delta(Y-1)U(Y),\qquad
 U\in\Z_p\langle Y\rangle,\qquad U\equiv-1\bmod p.
\]
Indeed use $(Y^j-1)/(Y-1)=1+\cdots+Y^{j-1}$ in the series
for $G(Y)-G(1)$. This proves the first case. In the second case
$G/\delta$ reduces to the affine polynomial $C_{k,r}/\delta+1-Y$.
Hensel lifting gives one simple root $u$ in $\Z_p$.
Since $u-1=-(C_{k,r}/\delta)/U(u)$, the indicated precision follows.
For every $Y\ne u$ the difference quotient of $G/\delta$ at $Y,u$
is congruent to $-1$ modulo $p$. This proves the valuation identity,
with $v_p(0)=+\infty$. Finally the order at zero of $F_{k,b}$ is
$k$ plus the order at zero of $G$. This proves the last assertion.
\end{proof}

\subsection{The exceptional height revisited}
In N16 take $p=17$, $h=2$, $m=1$, $k=1$, $r=2$. Then
$T=\Delta_1=\Delta_2=1$. The three residues used to prove
\eqref{eq:parity} give
\[
 \delta=p^2 C_{2,2}\equiv13p^2\bmod p^3,\qquad
 C_{1,2}/\delta\equiv(2/13)p\equiv8p\bmod p^2 .
\]
By Theorem~\ref{thm:twoseeds} there is a unique $u\in\Z_{17}$
with $u\equiv1+8p\bmod p^2$ giving the identity
\begin{equation}\label{eq:heightroot}
 v_p(F_{1,0}(pY))=4+v_p(Y)+v_p(Y-u)\qquad(Y\in\Z_p).
\end{equation}
Indeed $F_{1,0}(pY)=p^2Y G(Y)$. The exceptional height uses
$Y=1$, one digit from this root. Later even heights have
$Y=p^{r-2}$ and hence unit distance from it. The zero $pu$ is a
simple zero of the analytic series on this class of heights for the
fixed multiplier $1$. None of the original finite differences
vanishes.

\subsection{Exact evaluation of the initial values}
To obtain the numerical entries above, choose a maximum cutoff
$L$ and set $T_{-1}=0$, $T_0=1$. For $1\le j<L$ compute
\[
 jT_j=(2j-1)b_0T_{j-1}-(j-1)\Delta T_{j-2},
 \qquad\Delta=b_0^2-4c .
\]
This follows by taking coefficients in the logarithmic derivative
of $(1-2b_0t+\Delta t^2)^{-1/2}$, the generating function obtained
by expanding the binomial formula for $T_j(b_0,c)$. Remove the
$p$-part of $j$ by exact division of a representative before
inverting its unit part. Accumulate the two weighted sums of the
introduction at each requested length. Subtract the two scaled
prefixes giving $d_r$, then replace each current list $(x_r)$ by
$(x_{r+h}-p^{h(2+i)}x_r)$ at step $i=0,\ldots,k-1$. Divide by
the denominator of $C_{k,r}$ in Theorem~\ref{thm:double-family}.
For a single residue keep one digit beyond its $p$-valuation in
the original sums. The forbidden digit sets are obtained by this
calculation at $m=1,\ldots,p-1$ and by direct reduction of the
unweighted coefficients.

To justify the guard
digits, let $P(t)=1-2b_0t+\Delta t^2$ and suppose every recurrence
residual is divisible by $p^a$. The error series $e$ has zero constant
term and satisfies $P e'+P'e/2=R$, $R\in p^a\mathbb Z_p[[t]]$
through the required orders. Thus
$e=P^{-1/2}\int_0^t R(u)P(u)^{-1/2}\,du$.
Both factors $P^{-1/2}$ have integral coefficients. The maximum loss
through index $L-1$ is $\lfloor\log_p(L-1)\rfloor$ powers of $p$.
The recurrence keeps exactly this guard and tests divisibility before
each nonunit division. This finite calculation establishes the initial
digits independently of the transfer construction.

\section{Reflection for complementary Gauss parameters}\label{sec:gauss}
The elliptic calculation for N16 suggests a question that is independent
of its rational pullback. Which part of the midpoint argument survives
for a general pair $a,1-a$? We prove Theorem~\ref{thm:gaussmain}
by retaining both jets of the Gauss equation. This is a concrete
calculation in the setting of parameter-dependent Gauss transports
studied by Baldassarri and Cailotto \cite{BC}. For general Frobenius
structures with logarithmic solutions see Asakura and Hagihara
\cite{AH}. Zhi-Hong Sun \cite{SunLeg} proved the polynomial reflection
congruence modulo $p^2$ for generalized Legendre polynomials. With his
parameter equal to $-a$ and argument $1-2\lambda$ his sign is the one
below. Our calculation concerns the whole matrix, the two finite
moments and the resulting endpoint. We do not assume priority for
the underlying hypergeometric symmetry.

\subsection{A digit interpolation without divisions by parameter factors}
In this section $p$ is any odd prime. As in the introduction let
$j$ represent $-a\bmod p$ in $[0,p-1]$, put $a'=(a+j)/p$ and
write $j'=p-1-j$. Then $1-a'=(1-a+j')/p$. For $Y$ an indeterminate
put
\[
 R_a(Y)=
 \frac{\displaystyle\prod_{\substack{0\le i<p\\ i\ne j}}(Y+a+i)
              \prod_{\substack{0\le i<p\\ i\ne j'}}(Y+1-a+i)}
      {\displaystyle\prod_{i=1}^{p-1}(Y+i)^2}.
\]
Each product in the numerator reduces to $Y^{p-1}-1$ modulo $p$,
so Lemma~\ref{lem:newton} supplies an interpolation $\Phi_a$ with
$\Phi_a(0)=1$, $\Phi_a(n+1)=R_a(pn)\Phi_a(n)$. It is a unit in the
restricted ring since its positive-degree coefficients vanish modulo
$p$. Define
\[
 R_{a,k}(X)=\Phi_a(X)
 \prod_{i=0}^{k-1}
 \frac{(pX+a+i)(pX+1-a+i)}{(pX+1+i)^2},\qquad 0\le k<p.
\]
The denominator factors in the finite product are units in the
variable $pX$ at zero. Thus $R_{a,k}\in\mathcal A_{\omega_p}$.
Removing the two exceptional factors in each full block and
restoring $k$ factors in the last block gives
\begin{equation}\label{eq:dashdigit}
 b_{pn+k}(a)=R_{a,k}(n)b_n(a').
\end{equation}
In detail, in the block starting at $pt$, the removed numerator
factors are $p(t+a')$ and $p(t+1-a')$, while the removed denominator
is $p^2(t+1)^2$. Their product over $0\le t<n$ gives $b_n(a')$.
This proof still works when a coefficient is zero.

Let $D=\lambda(1-\lambda)\partial_\lambda$ and
$\theta=\lambda\partial_\lambda$. With $c_a=a(1-a)\lambda(1-\lambda)$
consider
\[
 \theta^2 y=\lambda(\theta+a)(\theta+1-a)y,\quad
 D^2 y=c_a y,\quad
 \mathcal A_a(\lambda)=\begin{pmatrix}0&1\\c_a&0\end{pmatrix}.
\]
The first two equations are equivalent, by differentiating
$Dy=(1-\lambda)\theta y$. Use the lift and the polynomial
\[
 q=\lambda^p+(1-\lambda)^p,\qquad\lambda^*=\lambda^p/q.
\]
Here $q\in1+p\Z_p[\lambda]$ and $D\lambda^*=p\lambda^*(1-\lambda^*)$.
Holding the coefficients fixed, we define the symbols
\[
 P_i(X)=(1-\lambda)^i q^X
            \sum_{k=0}^{p-1}(pX+k)^i R_{a,k}(X)\lambda^k,\qquad i=0,1.
\]
They have coefficient weight $\omega_p$ in $X$, uniformly for
$|\lambda|_p\le1$. The operator on the target jet is
\[
 KQ=X^2Q(X)-\lambda^*(X+a')(X+1-a')Q(X+1).
\]
In the $p$-adic completion of $\Z_p[\lambda,(1-\lambda)^{-1}]$ write
\begin{align}
 P_i(X)&=r_{i0}+r_{i1}X+KQ_i(X),\label{eq:gaussdiv}\\
 \mathcal B_a(\lambda)&=
 \begin{pmatrix}
 r_{00}&r_{01}/(1-\lambda^*)\\
 r_{10}&r_{11}/(1-\lambda^*)
 \end{pmatrix}.\notag
\end{align}
The pivot is $1-\lambda^*=(1-\lambda)^p/q$, a unit in this ring.
Descending division works modulo every power of $p$, as in
Section~\ref{sec:quot}. The quotients have coefficient bounds
\begin{equation}\label{eq:gausscoeff}
              v_p([X^i]Q_\nu)\ge\omega_p(i+2).
\end{equation}
Indeed a coefficient of degree $i$ in the quotient can only use
input degrees $\ge i+2$. For a target solution $y$,
$(KQ)(\theta_*)y=0$ at the target with
$\theta_*=\lambda^*\partial_{\lambda^*}$, since
$Q(\theta_*)\lambda^*=\lambda^*Q(\theta_*+1)$ before evaluation.
This explains the second column in \eqref{eq:gaussdiv}.

\subsection{The logarithmic normalization}
We first prove the claimed reflection for a dense set of rational
parameters in $(0,1)$. Take the negative of a purely periodic
$p$-adic integer whose digits include at least one digit strictly
between $0$ and $p-1$. More explicitly, a digit block representing
$0<B<p^t-1$ gives $a=B/(p^t-1)$. To prescribe any finite initial
digits of $-a$ use those digits followed by a digit $1$ in the block.
For such an $a$ the map $a\mapsto a'$ rotates the block of $-a$.
Every parameter in this orbit is rational in $(0,1)$ and has
denominator prime to $p$.

For these parameters put
\[
 \begin{aligned}
 h_n(a)&=\sum_{t=0}^{n-1}
 \left(\frac1{a+t}+\frac1{1-a+t}-\frac2{1+t}\right),\\
 f_a(\lambda)&=\sum_{n\ge0}b_n(a)\lambda^n,\qquad
 l_a=f_a\log\lambda+\sum_{n\ge0}b_n(a)h_n(a)\lambda^n .
 \end{aligned}
\]
The recurrence and Wronskian calculation of
Section~\ref{sec:reflect} give solutions with
\[
 Y_a=\begin{pmatrix}f_a&l_a\\Df_a&Dl_a\end{pmatrix},
 \qquad\det Y_a=1.
\]
Indeed the coefficient recursion has ratio
$(n-1+a)(n-a)/n^2$, and its logarithmic derivative in the shifted
index gives $h_n-h_{n-1}$. The nonlogarithmic entries converge in
the open unit disc. To see this, write $a=A/B$ in lowest terms.
The denominators in $h_n$ lose at most
$\lfloor\log_p(B(n+1))\rfloor$ digits.

Put $\beta_a=\Phi_a'(0)$, where the prime denotes differentiation
in $X$. Differentiating the interpolation recurrence is justified by
restricted-series uniqueness. Summing its logarithmic derivatives
at $0,\ldots,n-1$ yields
\[
 \frac{\Phi_a'(n)}{\Phi_a(n)}-\beta_a
 =\sum_{t=0}^{n-1}\frac{pR_a'(pt)}{R_a(pt)}
 =p h_{pn}(a)-h_n(a').
\]
The deleted two factors in the numerator and the one squared
denominator give exactly $h_n(a')$. Restoring the last digit
therefore gives
\[
 R_{a,k}'(n)=
   R_{a,k}(n)\{\beta_a+p h_{pn+k}(a)-h_n(a')\}.
\]
Apply the two symbols to the target logarithmic solution. As in
Section~\ref{sec:reflect}, the derivative of $q^X$ contributes
$\log q$ and $\log\lambda^*+\log q=p\log\lambda$.
The derivative of $pX+k$ supplies the term from differentiating the
logarithm in the second row. We obtain
\begin{equation}\label{eq:dashB}
 \mathcal B_a(\lambda)Y_{a'}(\lambda^*)
   =Y_a(\lambda)\begin{pmatrix}1&\beta_a\\0&p\end{pmatrix}.
\end{equation}
Thus $\det\mathcal B_a=p$ and
\[
 D\mathcal B_a=\mathcal A_a(\lambda)\mathcal B_a
                   -p\mathcal B_a\mathcal A_{a'}(\lambda^*).
\]
Both identities extend from the cusp to the completed localization
by injection of the expansion at zero, as in
Section~\ref{sec:reflect}.

\subsection{Extending and reflecting the matrix}
The two target and source equations can be different. We detail why
the argument at the second cusp still applies. On the annulus
$p^{-\varepsilon}\le|1-\lambda|_p\le1$ put $\varepsilon=1/(6p)$.
Each descending division step costs at most $p\varepsilon$ digits.
In degree $d$ at most $d$ such steps and one final division occur.
The available $\omega_p(d)\ge d/2$ leaves a bound
$d/2-(d+1)/6$ tending to infinity. Thus the Laurent expansions
converge on that annulus. For $z=1-\lambda$ and $z^*=1-\lambda^*$,
write $Y_a(z)=U_a^0(z)(I+K_0\log z)$ with $K_0=E_{12}$.
Both analytic factors $U_a^0,(U_a^0)^{-1}$ converge for $|z|_p<1$,
and likewise for $a'$. With $J_0=\operatorname{diag}(1,-1)$ put
\[
 C=(U_a^0(z))^{-1} J_0\mathcal B_a(1-z)J_0 U_{a'}^0(z^*)
                     (I+K_0\log(z^*/z^p)).
\]
The two reflected equations have the same nilpotent residue $K_0$.
Here $Y_a(z)$ uses the derivative $z(1-z)\partial_z$ in its second
row. The two copies of $J_0$ reverse the derivative at source
and target.
Differentiating gives $z\partial_z C=K_0C-pCK_0$, exactly as in
Section~\ref{sec:reflect}. All nonconstant Laurent coefficients
vanish by nilpotence. More explicitly, at each Laurent index $l\ne0$
the coefficient $C_l$ satisfies
$(lI-\mathcal N)C_l=0$ with $\mathcal N(M)=K_0 M-pM K_0$.
The inverse of $lI-\mathcal N$ is
$l^{-1}I+l^{-2}\mathcal N+l^{-3}\mathcal N^2$ since
$\mathcal N^3=0$. Since $z^*/z^p=1/q$, the factors just removed
are analytic over the open disc. Laurent uniqueness eliminates the
negative powers of $z$ in $\mathcal B_a$. Its original coefficients
in the completed Laurent ring were integral and tended to zero at
both ends. Hence $\mathcal B_a\in\Z_p\langle\lambda\rangle^{2\times2}$.

The ratio $J_0\mathcal B_a(1-\lambda)J_0\mathcal B_a(\lambda)^{-1}$
is a horizontal endomorphism of the source because reflection
commutes with the lift on both sides. As in
Section~\ref{sec:reflect}, it is conjugate by $Y_a$ to
$\alpha I+\gamma K_0$. Its upper right entry is $\gamma f_a^2$.
We show that $f_a^2$ cannot be restricted. Reducing
\eqref{eq:dashdigit} modulo $p$ gives
\[
 f_a(\lambda)=H_a(\lambda) f_{a'}(\lambda^p),\qquad
 H_a=\sum_{k<p} b_k(a)\lambda^k
       \quad\text{over }\mathbb F_p.
\]
The polynomial $H_a$ has degree $\min(j,p-1-j)$, by examining
the first numerator divisible by $p$. Iterating through a period of
length $t$ gives $f_a=\mathcal H f_a^{p^t}$, where $\mathcal H$
is a product of these polynomials at successive powers of $\lambda$.
At least one factor has positive degree. A restricted $f_a^2$ would
reduce to a polynomial of constant term one satisfying
$1=\mathcal H^2(f_a^2)^{p^t-1}$, which is impossible.
We conclude $\gamma=0$, and taking determinants gives $\alpha^2=1$.
In the top left entry
at zero the sign is $H_a(1)$ modulo $p$ because the first row of
$\mathcal B_a$ reduces to $(H_a,0)$. Since
$a,1-a\equiv-j,1+j\bmod p$,
\[
 H_a(1)=\sum_{k=0}^j\binom jk\binom{-1-j}k
        =\binom{-1}j=(-1)^j
          \quad\text{in }\mathbb F_p .
\]
The sign is determined since $p$ is odd.

We now pass to \emph{every} $a\in\Z_p$, including integral
parameters at which the logarithmic expression above could be
undefined. In a fixed residue class of $a$ the excluded indices
$j,j'$ are constant. For each integer $n$, $\Phi_a(n)$ is a
continuous finite product with unit denominator. The Newton
coefficients in Lemma~\ref{lem:newton} are continuous finite
differences, with uniform norm bound $p^{-d+v_p(d!)}$ for the
term of index $d$. Thus $\Phi_a$ is continuous in coefficient
norm. The finite digit products inherit this continuity, as does
the division \eqref{eq:gaussdiv} by its integral degree bounds.
The restricted subring in $\lambda$ is closed in the completed
Laurent ring, since in $z=1-\lambda$ it is defined by vanishing of
all negative coefficients. Its norm there is the Gauss norm, as the
change $\lambda\leftrightarrow1-z$ preserves it. We can therefore
pass to the limit in the determinant, horizontal equation and
reflection, giving the exact identity
\[
       J_0\mathcal B_a(1-\lambda)J_0=(-1)^j\mathcal B_a(\lambda).
\]
This argument takes limits of the digit matrices alone. It requires
no uniform convergence claim about the logarithmic solutions in $a$.

\subsection{The middle jet and the two finite moments}
Set $B_a=\mathcal B_a(1/2)$. The reflection identity gives the
announced diagonal or anti-diagonal form. Modulo $p$ the first
column is $(H_a,DH_a)^{\mathsf t}$ at the midpoint, by the two
symbols. The polynomial $H_a$ satisfies the Gauss equation modulo
$p$ by its coefficient recursion and termination in degree at most
$(p-1)/2$. At an ordinary point $\lambda=1/2$ it cannot have both
value and derivative zero. Otherwise the first nonvanishing term in
its Taylor expansion there has degree $2\le d<p$, and the coefficient
in degree $d-2$ of its equation has nonzero factor
$d(d-1)\lambda^2(1-\lambda)$ at $1/2$. This proves the unit assertion.
More generally the central coordinate of the $2s$th symmetric power,
in the basis $y^{2s-i}(Dy)^i$, has multiplier $((-1)^jp)^s$,
since the product of the two nonzero entries is $(-1)^j p$.

To finish the proof of Theorem~\ref{thm:gaussmain}, at the midpoint
we have $\lambda^*=\lambda$ and $q=2^{1-p}$. Put
$G(n)=2^{-n}b_n(a')$. By \eqref{eq:dashdigit},
$G(n)P_i(n)$ is the contribution of the block $pn,\ldots,pn+p-1$
to moment $i$. The remainder contributes exactly the row of
$B_a$ on $(1,n/2)^{\mathsf t}G(n)$. Finally
\[
 G(n)(KQ_i)(n)
    =n^2G(n)Q_i(n)-(n+1)^2G(n+1)Q_i(n+1).
\]
Summation gives $U_a=-p^{-2}(Q_0,Q_1)^{\mathsf t}$ and
\eqref{eq:gausscoeff} gives the stated bound. No division by
$G(n)$ has been used, so the result includes terminating series.

\section{Higher differences on a parameter orbit}\label{sec:filters}
The new endpoint can be iterated even when a single digit changes
the parameter. The following scalar observation also explains the
role of the short coefficient in factorial examples.

\begin{corollary}\label{cor:orders}
Suppose $G_i(n)$ are integral scalars indexed by $i\bmod h$ with
\[
 G_i(pn)=\Psi_i(n)G_{i+1}(n),\qquad
 \Psi_i(0)=1,\quad \Psi_i\in\mathcal A_{\omega_p}.
\]
For $N=mp^{r-1}$ let $d_r=(pN)^s f(N)G_0(N)$ with
$f\in\mathcal M_l$, where $l$ satisfies \eqref{eq:compat-w} for
matrix weight $\omega_p$. Set
\[
 e_k=h\left(sk+\binom{k}{2}\right),\qquad
 \mathcal L_k=\prod_{i<k}(E^h-p^{h(s+i)}).
\]
Then
\[
 (\mathcal L_k d)_r
 \in G_{(r-1)\bmod h}(m)\, m^{s+k}p^{(s+k)r+e_k-k+l(k)}O .
\]
\end{corollary}
\begin{proof}
Use the column with entries $G_i$ and the matrix having $\Psi_i$
in position $(i,i+1)$ cyclically. Its constant matrix is a
permutation of order dividing $h$, so use $P_i=T-1$ in
Theorem~\ref{thm:boundary-analytic}. Every $h$-step product is
diagonal, so every row in its proof remains supported on coordinate
zero. At $N$ the corresponding entry is $G_0(N)$, equal to
$G_{r-1}(m)$ times a product of units. Indeed $\Psi_i\equiv1\bmod p$
at every integer. This proves the stated individual factor,
including when it vanishes.
\end{proof}

\subsection{All lengths for rational parameters}
For a rational $a\in(0,1)\cap\Z_p$ write $a_0=a$, $a_{i+1}=a_i'$.
If $a=A/B$ in lowest terms, the numerators of $a_i$ represent
$p^{-i}A\bmod B$ in $[1,B-1]$, as follows immediately from
$pa_{i+1}=a_i+j_i$. One may take for $h$ the least positive integer
with $p^h\equiv\pm1\bmod B$ since $b_n(u)=b_n(1-u)$ and the dash
map preserves complementary pairs. For the error column
\[
 d_r=Z_{mp^r}(a)-B_a Z_{mp^{r-1}}(a_1)
\]
the construction of Theorem~\ref{thm:gaussmain} gives
\[
 G_i(n)=2^{-n}b_n(a_{i+1}),\qquad
 \Psi_i(X)=\Phi_{a_{i+1}}(X)(2^{1-p})^X .
\]
The functions $\Phi$ also agree on complementary pairs by their
defining products. Take $s=2$ and $l(k)=\omega_p(k+2)-2$.
Subadditivity gives \eqref{eq:compat-w}. Applying
Corollary~\ref{cor:orders} to each coordinate yields
\[
 (\mathcal L_k d)_r\in
 b_m(a_r)\,m^{2+k}p^{(2+k)r+h(2k+\binom{k}{2})-k+\omega_p(k+2)-2}
 \Z_p^2 .
\]
For $k\le p-3$ the last contribution $-k+\omega_p(k+2)-2$
is zero. For example $a=1/7$ gives $h=1$ at primes
$p\equiv\pm1\bmod7$ and $h=3$ at $p\equiv\pm2,\pm3\bmod7$,
always with $p$ odd and $p\ne7$. More generally this argument works
on a finite cycle of coefficient sequences, regardless of the chosen
parameter representatives.

\subsection{Arbitrary upper parameters and the determinant}
The diagonal shape in Theorem~\ref{thm:gaussmain} comes from
reflection. The simultaneous transport and an exact determinant
persist for a regular pair in arbitrary rank, even when the
short coefficients come from different parameters. For the general
theory of Frobenius structures on hypergeometric equations see
Kedlaya's account of Dwork's construction \cite{Ked} and
Asakura--Hagihara \cite{AH}. Here the matrix is obtained by a
polynomial division which simultaneously retains the finite-sum
error. The only lower parameters in the series are ones.

Take $p$ odd, $d\ge1$ and $\mathbf a=(a_1,\ldots,a_d)\in\Z_p^d$.
Write $j_i\in[0,p-1]$ for the integer congruent to $-a_i$ modulo $p$,
$a_i'=(a_i+j_i)/p$ and $J_*=\sum_i j_i$. Set
\[
 H_{\mathbf a}(X)=\prod_{i=1}^d(X+a_i)
       =X^d+\sum_{i=0}^{d-1}h_iX^i,\qquad
 b_n(\mathbf a)=\prod_{i=1}^d\frac{(a_i)_n}{n!}.
\]
Each factor is $(-1)^n\binom{-a_i}n\in\Z_p$. Let $O$ be the
integers of a finite extension of $\Q_p$. Choose
$x\in O$ with $1-x$ a unit and $q\in1+pO$. Put $x'=x^p/q$.
Use the moment column
\[
 \mathcal Z_n(\mathbf a,x)=
  \left(\sum_{m=0}^{n-1}m^i b_m(\mathbf a)x^m\right)_{0\le i<d},
 \qquad 0^0=1 .
\]

\begin{theorem}\label{thm:rankdash}
There are an integral $d$ by $d$ matrix $F$ and a column
$f\in O\langle X\rangle^d$ with
\begin{align*}
 \mathcal Z_{pn}(\mathbf a,x)-F\mathcal Z_n(\mathbf a',x')
     &=p^{\omega_p(d)} n^d b_n(\mathbf a')(x')^n f(n),\\
 v_p([X^i]f)&\ge\omega_p(i+d)-\omega_p(d),\\
 \det F&=p^{\binom d2}(1-x)^{J_*}
          \left(\frac{1-x'}{(1-x)^p}\right)^{\sum_i a_i'} .
\end{align*}
The last power uses the principal unit indicated. In particular
the determinant has valuation exactly $\binom d2$.
\end{theorem}
\begin{proof}
In Lemma~\ref{lem:newton} use
\[
 R(Y)=\prod_{i=1}^d
 \frac{\prod_{0\le k<p,\,k\ne j_i}(Y+a_i+k)}
      {\prod_{1\le k<p}(Y+k)} .
\]
Each ratio reduces to one. For its interpolation $\Phi$, define
\[
 A_k(Y)=\prod_{l=0}^{k-1}\frac{H_{\mathbf a}(Y+l)}{(Y+l+1)^d},
 \qquad
 C_i(X)=\Phi(X)q^X\sum_{k=0}^{p-1}(pX+k)^i A_k(pX)x^k .
\]
Here $0\le i\le d$ including the auxiliary final row.
As in \eqref{eq:dashdigit}, the digit identity is
$b_{pn+k}(\mathbf a)=\Phi(n)A_k(pn)b_n(\mathbf a')$.
All symbols obey weight $\omega_p$. The operator
\[
 KQ=X^dQ(X)-x'H_{\mathbf a'}(X)Q(X+1)
\]
has unit leading pivot $1-x'$. For each $i<d$ divide
$C_i=\sum_{l<d}F_{il}X^l+KQ_i$. The input degrees $\ge j+d$
are the only ones affecting degree $j$ of $Q_i$. Thus
$f_i=-Q_i/p^{\omega_p(d)}$ has the asserted bound.
Multiplying by $b_n(\mathbf a')(x')^n$ and summing, the two
primitive terms telescope by the coefficient recurrence, exactly
as in the two-moment proof. This establishes the first two claims.

To compute the determinant, initially take $q=1+pY$ with $Y$
an independent indeterminate and work in the $p$-adic completion
of $\Z_p[Y,x,(1-x)^{-1}]$. Here $1-x'$ is a unit since it
reduces to $(1-x)^p$. Take $\theta=x\partial_x$ at fixed $Y$.
Then
\[
 (\theta+pX)C_i=C_{i+1},\qquad
 (\theta+pX)KQ=K((\theta+pX)Q).
\]
The last row uses the identity
\begin{equation}\label{eq:lastdash}
  (1-x)C_d-x\sum_{i<d}h_i C_i=p^d K(\Phi q^X).
\end{equation}
Indeed $(pX+k)^d A_k(pX)=H_{\mathbf a}(pX+k-1)A_{k-1}(pX)$
for $k\ge1$. The first surviving term is $(pX)^d\Phi(X)q^X$.
At the other end
\[
 H_{\mathbf a}(pX+p-1)A_{p-1}(pX)
 =p^d H_{\mathbf a'}(X)R(pX).
\]
The interpolation satisfies $\Phi(X+1)=R(pX)\Phi(X)$ by
uniqueness. Now $x^p=x'q$ gives \eqref{eq:lastdash}.

Let $\mathcal C_{\mathbf a}(x)$ have superdiagonal ones,
last row $(xh_i/(1-x))_{i<d}$, and all remaining entries zero.
Taking remainders in the preceding identities gives
\[
 \theta F=\mathcal C_{\mathbf a}(x)F-pF\mathcal C_{\mathbf a'}(x').
\]
In this step multiplication by $X$ on the remainder polynomial
uses the relation $X^d\equiv x'\sum h'_iX^i/(1-x')$, with
$h'_i=[X^i]H_{\mathbf a'}(X)$. At $x=0$ the rows of $F$ are
$(pX)^i\Phi(X)q^X$ modulo $X^d$. They give an upper triangular
matrix of determinant $p^{\binom d2}$. By the determinant derivative
formula its logarithmic derivative is
\[
 \frac{x}{1-x}\sum a_i-\frac{p x'}{1-x'}\sum a_i'.
\]
This computation can be performed over the fraction field of the
formal cusp expansion. Since $\sum a_i=p\sum a_i'-J_*$, the
displayed formula in the theorem has this derivative and the same
initial value. Uniqueness in characteristic zero and the cusp
injection modulo successive powers of $p$ prove the determinant
identity in the completed ring. Specializing $Y=(q-1)/p$ and $x$
gives the claim. This argument leaves $q$ arbitrary throughout
specialization, without differentiating its eventual value.
\end{proof}

For $d=2$, $\mathbf a=(a,1-a)$, the jet change from ordinary
moments to $(1,D)$ multiplies the second source entry by $1-x$
and the second target entry by $1-x'$. The determinant above then
becomes $p$, as in Theorem~\ref{thm:gaussmain}.

\subsection{Higher differences in every rank}
Suppose now the $a_i$ are rational in $(0,1)$ with denominators
prime to $p$, and $x$ is a unit in an unramified extension with
Frobenius $\varphi$. Retain the condition that $1-x$ is a unit.
Write $\mathbf a^{[r]}$ for the $r$th iterate of the dash map,
and $x_r=\varphi^r x$. Take $h$ to be any common period of the
multiset of parameters and the point. Such a period exists by the
numerator calculation above and the finiteness of the extension.
With $F$ taken at $x'=x_1$, set
\[
 d_r=\mathcal Z_{mp^r}(\mathbf a,x)-
                   F\mathcal Z_{mp^{r-1}}(\mathbf a',x_1),\qquad
 \mathcal L_k=\prod_{i<k}(E^h-p^{h(d+i)}).
\]
For each $k\ge0$ we have
\[
 (\mathcal L_k d)_r\in b_m(\mathbf a^{[r]})\,m^{d+k}
 p^{(d+k)r+h(dk+\binom{k}{2})-k+\omega_p(k+d)-d}O^d .
\]
To prove this take $G_i(n)=b_n(\mathbf a^{[i+1]})x_{i+1}^n$
in Corollary~\ref{cor:orders}. Its transition is the corresponding
$\Phi$ times $(x_{i+1}^p/x_{i+2})^X$, hence has matrix weight
$\omega_p$. Multiply $d_r$ by $p^{d-\omega_p(d)}$ and use $s=d$,
$l(k)=\omega_p(k+d)-\omega_p(d)$. This weight is compatible by
subadditivity. Removing the scalar gives exactly the stated
exponent. When $k+d<p$ the expression $-k+\omega_p(k+d)-d$
vanishes. The matrix theorem itself also allows nonperiodic and
terminating parameters. Periodicity is used here to choose one
fixed difference operator at every height.

\subsection{The scalar factorial case}
Let $O$ be the integers in an unramified extension of $\Q_p$ with
Frobenius $\varphi$. Let $z$ be a unit with orbit length $h$,
and $g_n$ an integral balanced factorial ratio as in
Section~\ref{sec:omega}. For $G_i(n)=g_n(\varphi^{i+1} z)^n$
the transition is
\[
 \Psi_i(X)=\Phi(X)
 \left(\frac{(\varphi^{i+1}z)^p}{\varphi^{i+2}z}\right)^X .
\]
The quotient inside the power is a principal unit, so
Lemma~\ref{lem:newton} and the exponential estimate prove the
hypotheses. Consequently every error admitting the analytic
factorization in Corollary~\ref{cor:orders} satisfies that
corollary with the factor $g_m$. If $z\in\Z_p^\times$, $h=1$
and $d_r=S_{mp^r}-\gamma S_{mp^{r-1}}$ for a prefix sequence with
$S_0=0$, the additional assumption
$(m+1)^s g_{m+1}/g_m\in\Z_p$ gives for
$I_{a,m}=S_{(m+1)p^a}-S_{mp^a}$ the estimate
\[
 I_{a+1,m}-\gamma I_{a,m}\in p^{s(a+1)}g_m O,\qquad a,m\ge0 .
\]
Indeed subtract the estimates with $k=0$ for successive multipliers
and use the assumption on the upper coefficient.

\section{Lower parameters, moving poles and the determinant}\label{sec:lower}
The obstacle to repeating Theorem~\ref{thm:rankdash} with general
lower parameters occurs inside a single digit. A lower factorial can
meet a multiple of $p$ before the digit is finished. The corresponding
factor in the denominator is then $p(X+b')$. Its inverse can have a
pole on the very disc where coefficient estimates are needed. We keep
$X+b'$ in the short coefficient instead. This changes the lower
parameter on the short side by one and preserves a polynomial
division of the original rank. We compute the determinant even when
parameters coincide and give an explicit test for its vanishing.

\subsection{The change of the short coefficient}
Let $p$ be odd and let $\mathbf a,\mathbf b\in\Z_p^d$ with $d\ge1$.
Exclude nonpositive integer entries of $\mathbf b$. In a conventional
hypergeometric series one entry of $\mathbf b$ is $1$ for the
factorial. We initially allow even this entry to vary. For any $z\in
\Z_p$ denote by $j_z$ the representative of $-z$ in $[0,p-1]$ and
set $z'=(z+j_z)/p$. For $1\le i\le d$ put
\[
 m_i=\begin{cases}1+j_{b_i}&j_{b_i}<p-1,\\0&j_{b_i}=p-1,\end{cases}
 \qquad
 c_i=\begin{cases}1+b_i'&m_i>0,\\ b_i'&m_i=0.\end{cases}
\]
Thus the lower parameter $b_i$ is shifted precisely when its exceptional
factor occurs in a digit of length less than $p$. Write
\[
 \begin{aligned}
 t&=\#\{i:m_i>0\},\qquad s=d-t,\\
 B(X)&=\prod_{m_i>0}(X+b_i'),&
 D_0(X)&=\prod_{m_i=0}(X+b_i'-1),\\
 A_{\mathbf a}(X)&=\prod_i(X+a_i),&
 D_{\mathbf b}(X)&=\prod_i(X+b_i-1).
 \end{aligned}
\]
Use these polynomial conventions for any lists. In particular
$D_{\mathbf c}=D_0B$. For $n\ge0$ define
\[
 g_n(\mathbf a,\mathbf b)=\prod_i\frac{(a_i)_n}{(b_i)_n},
 \qquad
 \widetilde g_n=\frac{g_n(\mathbf a',\mathbf b')}{B(n)}
 =\frac{g_n(\mathbf a',\mathbf c)}{B(0)}.
\]
The excluded lower parameters ensure that all denominators are
nonzero. These quantities may have negative valuation. We keep
$B(0)$ in the normalization to make the ensuing error independent
of this constant.

Take $x,q,x'$ and $O$ as in Theorem~\ref{thm:rankdash}. In particular
$1-x$ is a unit, $q\in1+pO$ and $x'=x^p/q$. Define columns, indexed
by $0\le i<d$, by
\[
 Z_n=\left(\sum_{l<n}l^i g_l(\mathbf a,\mathbf b)x^l\right)_i,
 \qquad
 \widetilde Z_n=\left(\sum_{l<n}l^i\widetilde g_l(x')^l\right)_i ,
\]
where $l$ starts at zero. To measure the cost of each partial digit
use
\[
 v_k=\#\{i:j_{a_i}<k\},\quad u_k=\#\{i:j_{b_i}<k\},\quad
 \delta_k=v_k-u_k,\qquad
 e=-\min_{0\le k<p}\delta_k.
\]
Here $0\le e\le t$ since $k=0$ contributes zero. For $j\ge0$ put
\[
 \rho(j)=\omega_p(s+e+j)-e.
\]
This weight can start below zero. The simple prefix condition
$v_k\ge u_k$ for every $k<p$ gives $e=0$.

\begin{theorem}\label{thm:lower}
There are a matrix $F$ over $p^{-e}O$ and a restricted column $Q$
over $\operatorname{Frac}(O)$ with
$v_p([X^j]Q)\ge\rho(j)$ entrywise and
\begin{equation}\label{eq:lowerendpoint}
 Z_{pn}-F\widetilde Z_n
 =D_0(0)Q(0)-D_0(n)g_n(\mathbf a',\mathbf b')(x')^n Q(n).
\end{equation}
If at least one $b_i=1$, the first term vanishes. If all $s$
indices with $m_i=0$ have $b_i=1$, the second term contains
$n^s$. With the prefix condition and $s<p$ its analytic row
is divisible by $p^s$.
\end{theorem}

\begin{proof}
Use the full-block rational function and its interpolation
\[
 R(Y)=\frac{\prod_i\prod_{0\le l<p,\,l\ne j_{a_i}}(Y+a_i+l)}
             {\prod_i\prod_{0\le l<p,\,l\ne j_{b_i}}(Y+b_i+l)},
 \qquad \Phi(0)=1,\qquad \Phi(X+1)=R(pX)\Phi(X).
\]
The numerator and denominator reduce to $(Y^{p-1}-1)^d$.
Lemma~\ref{lem:newton} applies, including the functional equation
by uniqueness. Removing all exceptional factors gives
$g_{pn}(\mathbf a,\mathbf b)=\Phi(n)g_n(\mathbf a',\mathbf b')$.
For $0\le k<p$ let $U_k(Y)$ be the same quotient as $R(Y)$ with
both products over $l$ restricted to $0\le l<k$. Then
\begin{align}
 W_k(X)&=B(X)\prod_{i=1}^d\frac{(pX+a_i)_k}{(pX+b_i)_k}\notag\\
 &=p^{\delta_k}U_k(pX)
   \prod_{j_{a_i}<k}(X+a_i')
   \prod_{m_i>k}(X+b_i').\label{eq:lowerdigit}
\end{align}
The second line defines the function also at any removable singularity.
The residual polynomial has degree $t+\delta_k$, while $U_k(pX)$
is a unit with degree-$j$ coefficient divisible by $p^j$.

For $0\le i\le d$ form
\[
 C_i(X)=\Phi(X)q^X\sum_{k=0}^{p-1}(pX+k)^i W_k(X)x^k .
\]
At $X=n$, multiplication by $\widetilde g_n(x')^n$ restores
the whole block of moment $i$. The coefficient of degree $l$ in
the $k$th summand, including the common factor, has valuation at least
\[
 \delta_k+\omega_p\bigl(\max(0,l-t-\delta_k)\bigr)
 \ \ge\ -e+\omega_p\bigl(\max(0,l-t+e)\bigr).
\]
Indeed the factor other than $p^{\delta_k}$ and the residual
polynomial has weight $\omega_p$, and increasing $\delta_k$ by one
decreases the weight by at most one. For $i<d$ perform the division
\[
 C_i=\sum_{l<d}F_{il}X^l+KQ_i,\qquad
 KQ=D_{\mathbf c}(X)Q(X)-x'A_{\mathbf a'}(X)Q(X+1).
\]
The pivot $1-x'$ is a unit. Applying descending division to $p^e C_i$
modulo each power of $p$ gives compatible quotients and remainders.
Only degrees $l\ge d+j$ affect degree $j$ of the quotient, proving
the bound $\rho(j)$ after division by $p^e$.

Finally $D_{\mathbf c}(n+1)\widetilde g_{n+1}
=A_{\mathbf a'}(n)\widetilde g_n$ by the rising factorials.
The terms involving $KQ_i$ therefore telescope. At either endpoint
$D_{\mathbf c}(n)\widetilde g_n=D_0(n)g_n(\mathbf a',\mathbf b')$.
This proves \eqref{eq:lowerendpoint} without dividing by an upper
factor, including at a terminating parameter.
\end{proof}

For example, at $p=5$ take $\mathbf a=(1/2,1/2)$ and
$\mathbf b=(1,1/3)$. The upper indices are both $2$, and the lower
indices are $4,3$. Here $B(X)=X+2/3$, $s=1$ and $e=0$. The two
short moments involve the lower parameters $1,5/3$, with common
factor $3/2$. The endpoint involves $n g_n(\mathbf a',\mathbf b')$
with lower parameters $1,2/3$. Retaining this distinction gives a
simple recurrence in the height.

\subsection{A determinant including all collisions}
We give a formula with no divisions by differences of parameters.
It will in particular detect exactly when the transport loses rank.
Put
\[
 \eta_i=1-c_i,\qquad \zeta_i=1-b_i=p\eta_i+m_i,\qquad
 M=\sum_i m_i,\quad J=\sum_i j_{a_i},\quad
 H=\sum_i(a_i'+1-c_i).
\]
Order the lower parameters by increasing $m_i$. Write
$h_l=\#\{i:m_i=l\}$ and define
\[
 \begin{aligned}
 \kappa
 &=\sum_{l=0}^{p-1}\binom{h_l}{2}+\sum_i\delta_{m_i}
   =\binom{s}{2}+\sum_{i:m_i>0}v_{m_i}-\binom{t+1}{2},\\
 \Gamma
 &=p^\kappa\prod_i\bigl(\Phi(\eta_i)q^{\eta_i} U_{m_i}(p\eta_i)\bigr)
 \prod_{\substack{i,r\\j_{a_r}<m_i}}(a_r'-b_i')
 \prod_{\substack{i<l\\m_i<m_l}}(b_l-b_i).
 \end{aligned}
\]
For the second expression for $\kappa$ observe that
$\sum_i u_{m_i}$ counts each ordered pair of positive indices
with $m_l\le m_i$, including the diagonal. It equals
$\binom{t+1}{2}+\sum_{l>0}\binom{h_l}{2}$.

\begin{theorem}\label{thm:lowerdet}
The matrix from the division in Theorem~\ref{thm:lower} satisfies
\begin{equation}\label{eq:lowerdet}
 \det F=\Gamma\, x^M(1-x)^{J-M}
           \left(\frac{1-x'}{(1-x)^p}\right)^H .
\end{equation}
At $x\ne0$ its determinant vanishes precisely when
$a_r'=b_i'$ for some pair with $j_{a_r}<m_i$. Otherwise
\[
 v_p(\det F)=\kappa+M v_p(x)
             +\sum_{j_{a_r}<m_i}v_p(a_r'-b_i') .
\]
At $x=0$ the formula uses $0^0=1$, so singularity is equivalent to
$t>0$. In the case $\mathbf b=(1,\ldots,1)$ one recovers
Theorem~\ref{thm:rankdash}.
\end{theorem}

\begin{proof}
We first determine the differential equation of the determinant, then
compute its initial coefficient. As in the proof of
Theorem~\ref{thm:rankdash}, work with $q=1+pY$ and variable $x$
before specialization. The derivative $\theta=x\partial_x$ holds
$Y$ fixed. We have $(\theta+pX)C_i=C_{i+1}$ for $i<d$ and
$(\theta+pX)KQ=K((\theta+pX)Q)$ since $\theta x'=p x'$.
The identity for the last row is
\begin{equation}\label{eq:lowerlast}
 \sum_{i=0}^d[X^i](D_{\mathbf b}-xA_{\mathbf a})\,C_i
   =K\left(p^s\Phi(X)q^X\prod_{m_l>0}(pX+b_l-1)\right).
\end{equation}
Indeed all intermediate terms cancel by the ratio of consecutive
$W_k$. At the first endpoint one uses
\[
 D_{\mathbf b}(pX)B(X)
   =p^s D_{\mathbf c}(X)\prod_{m_l>0}(pX+b_l-1).
\]
At the other endpoint the complete numerator block and the denominator
block missing its last factor give
\[
 A_{\mathbf a}(pX+p-1) W_{p-1}(X)=
 p^s R(pX) A_{\mathbf a'}(X)\prod_{m_l>0}(pX+p+b_l-1).
\]
To see this, the complete block ratio is
$R(pX)A_{\mathbf a'}(X)/\prod_l(X+b_l')$. Restore the last
denominator via $\prod_l(pX+p+b_l-1)$ and multiply by $B(X)$.
The $m_l=0$ factors give $p^s$. Now $x^p=x'q$ and the recurrence
for $\Phi$ prove \eqref{eq:lowerlast}.

Write $\mathcal C(\mathbf a,\mathbf b,x)$ for the companion matrix
with superdiagonal ones and last row equal to the coefficients of
degrees $0,\ldots,d-1$ in $(xA_{\mathbf a}-D_{\mathbf b})/(1-x)$.
Passing to remainders gives
\[
 \theta F=\mathcal C(\mathbf a,\mathbf b,x)F
                   -pF\mathcal C(\mathbf a',\mathbf c,x').
\]
Here $X$ multiplies only the remainder polynomial after the
intertwining with $K$. Its degree-$d$ term is reduced using $K1$.
For $D=\det F$, multilinearity gives $\theta D$ equal to $D$ times
the trace difference, including when $D=0$. The source trace is
$\sum_i\zeta_i+x\sum_i(a_i+\zeta_i)/(1-x)$, so
\[
 \theta D=\left(M+\frac{x}{1-x}(pH-J+M)
                        -\frac{p x'}{1-x'}H\right)D .
\]
The two factors of \eqref{eq:lowerdet} following $x^M$ have constant
term one and supply the last two terms of the logarithmic derivative.
Dividing by these units in the formal expansion leaves the equation
$\theta D_1=MD_1$. Thus only the coefficient at $x^M$ remains to
be found.

Initially suppose the $\eta_i$ are pairwise distinct. Evaluate each
remainder at $\eta_i$, obtaining $F$ times the matrix with entries
$\eta_i^l$ in row $l$, column $i$. Since $D_{\mathbf c}(\eta_i)=0$,
the quotient term at this point is divisible by $x^p$ as a formal
series. For $k<m_i$ the product in \eqref{eq:lowerdigit} contains
$X+b_i'$, so $W_k(\eta_i)=0$ when $m_i>0$. Since $m_i<p$, the
evaluated column starts in degree at least $m_i$, with coefficient
\[
 \Phi(\eta_i)q^{\eta_i} W_{m_i}(\eta_i)
                   (\zeta_i^l)_{0\le l<d}.
\]
Taking determinants and dividing by the evaluation determinant gives
\[
 [x^M]D=\prod_i\bigl(\Phi(\eta_i)q^{\eta_i}W_{m_i}(\eta_i)\bigr)
             \prod_{i<l}\frac{\zeta_l-\zeta_i}{\eta_l-\eta_i}.
\]
For each pair with $m_i=m_l$ the difference quotient is $p$.
For $m_i<m_l$, $W_{m_i}(\eta_i)$ contains the factor
$\eta_i+b_l'=\eta_i-\eta_l$. It cancels the denominator and changes
the numerator to $b_l-b_i$. These use every residual lower factor
once. Each residual upper factor equals $a_r'-b_i'$ since $m_i>0$
whenever an upper index contributes. This is exactly $\Gamma$.

On fixed residue classes the formulas for $\Phi$ and $U_k$ are
continuous in the parameters, by the uniform Newton estimate in
Lemma~\ref{lem:newton}. The same is true for the quotient and
remainder after multiplying by $p^e$, by the degree bounds.
The expression for $\Gamma$ is continuous even at collisions.
Perturbing the $b_i$ inside their residue classes gives distinct
$\eta_i$ on a dense set. The formula follows by continuity and cusp
injection as in Theorem~\ref{thm:rankdash}. Finally $\Phi(\eta_i)$,
$q^{\eta_i}$ and $U_{m_i}(p\eta_i)$ are units, as is $b_l-b_i$
when $m_i<m_l$. This proves the assertions on singularity and valuation.
\end{proof}

The singularity test detects genuine degeneracy. For instance when
$p=5$ and $\mathbf a=\mathbf b=(1,1/2)$, the lower parameter $1/2$
has $m_i=3$ and the corresponding equal upper parameter has index $2$.
The determinant vanishes even though $e=0$. Conversely a repeated
lower parameter alone introduces no extra vanishing factor.

\subsection{The exact rank, including coincident exponents}
The vanishing of the determinant does not say how many independent
moments survive. We determine the entire row space. For this purpose
the order of the exceptional factors within a digit matters, even
when their dashed values are the same.

For every distinct root $\eta$ of $D_{\mathbf c}$ let $h(\eta)$
be its multiplicity. For $0\le k<p$ define
\[
 w_k(\eta)=\#\{i:m_i>k,\ b_i'=-\eta\}
             +\#\{i:j_{a_i}<k,\ a_i'=-\eta\}.
\]
These counts give exactly the order of vanishing of $W_k$ at
$\eta$ by \eqref{eq:lowerdigit}. Define the monic polynomial
\[
 H_*(X)=\prod_\eta(X-\eta)^{\ell(\eta)},\qquad
                  \ell(\eta)=\min_{0\le k<p} w_k(\eta).
\]
Here $\ell(\eta)\le w_0(\eta)\le h(\eta)$. A lower factor
disappearing at step $k$ may be replaced by an upper factor at
that step or earlier. The minimum counts the number of factors
that cannot be removed in the entire digit.

\begin{theorem}\label{thm:exactrank}
Identify row vectors with polynomials in $X$ of degree less
than $d$ in increasing powers. Over $\operatorname{Frac}(O)$, at
every allowed $x\ne0$ the row space of $F$ consists of all such
polynomials divisible by $H_*$. In particular
\[
                  \operatorname{rank}F=d-\sum_\eta\ell(\eta).
\]
At $x=0$ the corresponding polynomial is $B$ and the rank is $s$.
\end{theorem}
\begin{proof}
First $H_*$ divides both $D_{\mathbf c}$ and $A_{\mathbf a'}$,
the second assertion by taking $k=p-1$. It also divides every
$C_i$ by construction. Subtraction of the difference term $KQ_i$
therefore leaves a polynomial divisible by $H_*$. This proves the
upper bound, including when the proposed rank is zero.

Fix $q$. Write $R_i$ for the remainder defining row $i$ of $F$.
In the formal expansion at $x=0$, the terms of $KQ_i$ below degree
$p$ in $x$ are multiples of $D_{\mathbf c}$ since $x'=x^p/q$.
For each $\eta$ use columns of divided evaluations
\[
              ([T^j]R_i(\eta+T))_{0\le i<d},
                  \qquad 0\le j<h(\eta).
\]
These are linear combinations of the columns of $F$. Start with
a threshold $h(\eta)$ and run through $k=0,\ldots,p-1$.
Whenever $w_k(\eta)$ is smaller than the current threshold $b$,
select all columns with $w_k(\eta)\le j<b$ and reset the threshold
to $w_k(\eta)$. There are $h(\eta)-\ell(\eta)$ selected columns
in total for this root.

Each column selected at step $k$ starts at degree at least $k$
in $x$. Its coefficient at that degree is
\[
 [T^{j-w_k(\eta)}]\,
 \frac{\Phi(\eta+T)q^{\eta+T} W_k(\eta+T)}{T^{w_k(\eta)}}
             \big((p\eta+k+pT)^i\big)_{0\le i<d}.
\]
The scalar series has nonzero constant. Consequently these
leading columns differ by invertible triangular operations from
successive divided derivatives at $p\eta+k$ of the column of
monomials, starting at order zero. Distinct pairs $(\eta,k)$
give distinct points, first by reducing modulo $p$ and then by
cancelling $p$. The derivative columns are linearly independent
by polynomial interpolation with multiplicities. Indeed reduction
modulo the pairwise coprime powers of the linear factors is
surjective on polynomials of degree less than their total degree.
A minor of the selected columns thus has nonzero leading term,
by removing $x^k$ from each column selected at step $k$.
This proves the exact rank over the field of Laurent series.
At $x=0$ precisely the selections at $k=0$ contribute, giving
$d-\deg B=s$ independent columns. The rows there are divisible
by $B$ by the same remainder argument with $x'=0$.
Finally, at any allowed nonzero $x_0$ the two companion matrices
in the horizontal equation are regular. Over the characteristic-zero
formal series field at $x_0$, left and right fundamental matrices
with identity constant terms exist recursively by division by the
successive positive integers. Thus $F$ is formally equivalent to
the constant matrix $F(x_0)$. A smaller rank at $x_0$ would make
the Taylor series of every minor of the predicted size zero.
Expansion at $x_0$ is injective on the coefficient algebra
$O\langle x,(1-x)^{-1}\rangle[1/p]$. Indeed clear powers of a
uniformizer and reduce a nonzero element to a nonzero rational
function with denominator a power of $1-x$. Its expansion at the
reduction of $x_0$ is nonzero. This contradicts the minor found
at the cusp and proves the result.
\end{proof}

For instance, at $p=5$ let $\mathbf b=(1,1/2,1/2,1/2)$.
The last three factors have $m_i=3$ and $b_i'=1/2$. In
$\mathbf a=(1,1,1/2,1/2)$ precisely two such factors are
replaced by step three. Thus $H_*=(X+1/2)^2$ and the rank is two
for nonzero $x$. Replacing either of those upper halves by $1$
increases the rank to three. The program \texttt{rank5.py} checks
the column selection against direct polynomial elimination.
The change back to unshifted moments has a separate kernel.

\subsection{Elementary divisors at the cusp}
The same thresholds determine how fast the rank drops. Write
$K=\operatorname{Frac}(O)$ and hold $q$ fixed. For $0\le k<p$
and each root $\eta$ define
\[
 b_k(\eta)=\min\{h(\eta),w_0(\eta),\ldots,w_{k-1}(\eta)\},\qquad
 n_k=\sum_\eta\max(0,b_k(\eta)-w_k(\eta)).
\]
Here $b_0(\eta)=h(\eta)$. Form the increasing list
$\nu_1,\ldots,\nu_R$ by repeating $k$ exactly $n_k$ times,
where $R=d-\deg H_*$. For $1\le j\le R$ set
$\sigma_j=\sum_{i=1}^j\nu_i$. We consider orders in the variable
$x$ first, and valuations of specializations second.

\begin{theorem}\label{thm:cuspsmith}
Over $K[[x]]$ the nonzero elementary factors of $F$ are $x^{\nu_i}$,
with the remaining $d-R$ diagonal entries zero. In particular
the rank of multiplication by $F$ on $(K[x]/x^L)^d$ as a $K$-linear
map is
\[
                  \sum_{k=0}^{p-1} n_k\max(0,L-k)
                  \qquad(L\ge1).
\]
For a $j$ by $j$ minor $M$ let
$\beta_j=\min_M v_p([x^{\sigma_j}]M)$, using $v_p(0)=+\infty$,
and put $\sigma_0=\beta_0=0$. At any nonzero $x_0\in O$ with
\[
 v_p(x_0)>\max\big(\{0\}\cup\{\beta_j+je:1\le j\le R\}\big)
\]
the finite valuations of the elementary factors of $F(x_0)$ over
the valuation ring, in increasing order, are exactly
\[
                 \nu_j v_p(x_0)+\beta_j-\beta_{j-1}
                         \qquad(1\le j\le R).
\]
A common power of $p$ may be cleared first if the matrix has
denominators.
\end{theorem}
\begin{proof}
The divided evaluations in the proof of Theorem~\ref{thm:exactrank}
form an invertible constant change of columns, by interpolation
modulo the powers of $X-\eta$. The columns of orders below
$\ell(\eta)$ vanish identically. Divide each column selected at
step $k$ by $x^k$. Its constant vector is the leading vector of
that proof, and all these constant vectors together are independent.
Complete them to a basis by adjoining constant columns. The resulting
square matrix is invertible over $K[[x]]$, so its inverse on the
left gives the asserted diagonal form. Modulo $x^L$ each surviving
power $x^k$ has image of dimension $\max(0,L-k)$.

The smallest order of a $j$ by $j$ minor is therefore $\sigma_j$.
This follows by expansion of minors of a product in both directions
under the invertible operations. In particular $\beta_j$ is finite.
Before the change of columns every coefficient of $F$ at the cusp
has valuation at least $-e$, by the integral construction in
Theorem~\ref{thm:lower} and the expansion of $(1-x)^{-1}$.
Thus every coefficient of such a minor has valuation at least
$-je$. At the stated arguments all terms of order above $\sigma_j$
have valuation at least
\[
 -je+(\sigma_j+1)v_p(x_0)>\beta_j+\sigma_j v_p(x_0).
\]
A minor attaining the minimum leading valuation gives equality
with the right side for its full value. Successive differences of
these minimum valuations of minors give the assertion by diagonal
reduction over the valuation ring.
\end{proof}

For the two rank examples at five above, the lists are $(0,3)$
and $(0,3,3)$. The second column in the first example disappears
for every truncation modulo $x^L$ with $L\le3$. Thus even recording
the exact rank off the cusp and at the cusp would omit an order
of vanishing. The test in \texttt{smith6.py} expands the first
digit as a block matrix and compares the truncated ranks directly.

\subsection{Returning to the ordinary short moments}
A finite change of lower parameters has an explicit cost. Let
$Z_n'$ use $g_l(\mathbf a',\mathbf b')$ instead of $\widetilde g_l$
and argument $x'$. In the division of Theorem~\ref{thm:lower} put
\[
 B(X)X^i=\sum_{l<d}L_{il}X^l+KR_i(X),\qquad 0\le i<d .
\]
Here $L$ is integral and $\deg R_i<t$, with $R_i=0$ for $t=0$.

\begin{proposition}\label{prop:contiguous}
The change of moments has determinant
\[
 \det L=(-1)^{(d-1)t}
       \left(\frac{x'}{1-x'}\right)^t
       \prod_{m_i>0}\prod_{r=1}^d(a_r'-b_i').
\]
When this determinant is nonzero, \eqref{eq:lowerendpoint} holds
with $(\widetilde Z_n,F,Q)$ replaced simultaneously by
$(Z_n',F L^{-1},Q-FL^{-1}R)$. Write $b_*=v_p(\det L)$.
Then $FL^{-1}$ and the coefficients of the new primitive have
valuation at least $-e-b_*$. For degrees $j\ge t$ the original
bound $\rho(j)$ on the primitive survives unchanged.
\end{proposition}
\begin{proof}
Use increasing monomial bases and consider
\[
 (P,Q_0)\longmapsto B P-KQ_0,\qquad
 \deg P<d,\quad\deg Q_0<t
\]
with codomain of degree less than $d+t$. Replacing the first $d$
image columns by their remainders changes no determinant since the
subtracted multiples of $K$ are in the last $t$ columns.
The second block has leading coefficients $-(1-x')$ in successive
degrees $d,\ldots,d+t-1$. Thus the determinant is
$(-1)^t(1-x')^t\det L$.

On the other hand the output is
$B(P-D_0Q_0)+x'A_{\mathbf a'}Q_0(X+1)$. The triangular changes
$P\mapsto P-D_0Q_0$ and $Q_0\mapsto Q_0(X+1)$ preserve the determinant.
Move the last $t$ columns to the front, with sign $(-1)^{dt}$, and
reduce them modulo $B$. The remaining $d$ columns have unit leading
coefficient, now in degrees $t,\ldots,t+d-1$. The first block thus
contributes $(x')^t$ times the determinant of multiplication by
$A_{\mathbf a'}$ modulo $B$. For distinct roots of $B$ evaluation
diagonalizes this multiplication, giving $\prod_{m_i>0}
A_{\mathbf a'}(-b_i')$. The same formula holds for repeated roots
by polynomial identity. Comparison proves the determinant formula.

Multiplying the defining division of $B X^i$ by the short
coefficient and telescoping gives
\[
 Z_n'=L\widetilde Z_n+D_0(0)R(0)
    -D_0(n)g_n(\mathbf a',\mathbf b')(x')^n R(n).
\]
Elimination and the integral adjugate of $L$ prove the remaining
claims. The correction is supported in degrees less than $t$.
\end{proof}

The same block calculation determines the rank without any
invertibility assumption. For $x'\ne0$ it is
$d-\deg\gcd(B,A_{\mathbf a'})$. Indeed, triangular elimination
of the last $t$ columns in the first description gives rank
$t+\operatorname{rank}L$. Reduction modulo $B$ in the second
description gives rank $d$ plus the rank of multiplication by
$A_{\mathbf a'}$ modulo $B$. The latter kernel consists of the
multiples of $B/\gcd(B,A_{\mathbf a'})$ modulo $B$. At $x'=0$
the rank of $L$ is $d-t$ by ordinary reduction modulo $D_0B$.

In particular, if $x$ and all differences $a_r'-b_i'$ with $m_i>0$
are units, then $b_*=0$. In this case the prefix condition suffices
for integrality of the matrix acting on the ordinary short moments.
This condition on differences concerns more pairs than the
singularity test for the original shifted transport. The two tests
answer different questions.

\subsection{What higher differences require}
Suppose now all parameters are rational in $(0,1]$ with denominators
prime to $p$, and at least one lower parameter equals $1$. Let $s_1$
be their number. Retain the unramified unit point and Frobenius from
Section~\ref{sec:filters}, and choose $h$ a common period of the point
and both multisets under the ordinary dash map. The entry $1$ is fixed
by that map. For $N=mp^{r-1}$ put $d_r=Z_{pN}-F\widetilde Z_N$ and
$\mathcal L_k=\prod_{i<k}(E^h-p^{h(s_1+i)})$. The parameter $q$ in
the construction is $x^p/\varphi(x)$.
Then
\begin{align}
 (\mathcal L_k d)_r
 &\in g_m(\mathbf a^{[r]},\mathbf b^{[r]})m^{s_1+k}
        p^{\,s_1(r-1)+k(r-1)+h(s_1k+\binom{k}{2})+\tau(k)}O^d,
 \label{eq:lowerdif}\\
 \tau(k)&=\omega_p\bigl(s+e+\max(0,k-s+s_1)\bigr)-e.\notag
\end{align}
The containment is in a fractional ideal. If $s=s_1$, $e=0$ and
$k+s<p$, the exponent is $(s+k)r+h(sk+\binom{k}{2})$.

Indeed $D_0(X)=X^{s_1}P(X)$ where $P$ is integral of degree $s-s_1$.
The coefficients of $P Q$ have valuations at least $\tau(k)$ in
degree $k$, by convolution. The normalized weight
$l(k)=\tau(k)-\tau(0)$ satisfies \eqref{eq:compat-w} by monotonicity
and subadditivity of $\omega_p$. Apply Corollary~\ref{cor:orders} to
$p^{s_1-\tau(0)}d_r$, with scalar sequences
\[
 G_i(n)=g_n(\mathbf a^{[i+1]},\mathbf b^{[i+1]})
                                 (\varphi^{i+1}x)^n.
\]
Their transitions are the full-block $\Phi$ for those lists times
$((\varphi^{i+1}x)^p/\varphi^{i+2}x)^X$. For each fixed $m$, one
can clear all denominators of $G_i(m)$ by one scalar since the orbit
is finite. This also clears every $G_i(mp^j)$ since the transitions
are units. The proof of the corollary uses just these arguments.
Cancelling the scalar proves \eqref{eq:lowerdif}. The shifted list
$\mathbf c$ is needed in the short moments, whereas the orbit used
to control the endpoint is the ordinary dash orbit.

For ordinary short moments in Proposition~\ref{prop:contiguous}
one gets a parallel statement when $\det L\ne0$. For $t>0$
write $B_*=\lceil b_*\rceil$ and replace $\tau(k)$ in
\eqref{eq:lowerdif} by
\[
 \tau_{\rm ord}(k)=-e-B_*+
     \omega_p\bigl(\max(0,k-d+s_1+1)\bigr).
\]
Indeed before multiplication by $P$ the new primitive has coefficient
bound $-e-B_*+\omega_p(\max(0,j-t+1))$ in degree $j$. For $j<t$
this is the adjugate estimate, and for $j\ge t$ it follows from
$\rho(j)$. Multiplication by $P$ shifts the argument of the weight
down by at most $s-s_1$. The resulting normalized weight is compatible
by subadditivity, so the proof above applies verbatim. For $t=0$ the
two short columns already agree.

\subsection{A finite sufficient test for integral short coefficients}
For a parameter $z$ the unique location of a multiple of $p^l$ in
the first block of length $p^l$ is
\[
 j_z^{(l)}=\sum_{i=0}^{l-1}p^i j_{z^{[i]}}.
\]
Indeed $z+j_z^{(l)}=p^l z^{[l]}$. Take a common period $h_0$
fixing each parameter individually. For each rotation of the two lists
and each $1\le l\le h_0$, sort the upper and lower locations separately.
Suppose each sorted upper location is at most the corresponding lower
location. Then every short coefficient $g_m$ in \eqref{eq:lowerdif}
is integral.

To prove this, for $l>h_0$ compare only the highest $h_0$ digits
of the locations, using the test for the rotation starting at
$l-h_0$. If two such strings agree, their lower digits agree as well
by periodicity. Thus sorting those strings gives the required
inequalities on full locations for every $l$. Complete blocks of
length $p^l$ contribute equally to the counts of factors divisible
by $p^l$ in the numerator and denominator. In the partial block, each
lower location reached by the cutoff has its paired upper location
reached too. Summing over $l$ proves the claim.

Testing only $l=1$ in every rotation would fail. At $p=3$ take
$\mathbf a=(1/4,3/4)$ and $\mathbf b=(1,1/8)$. The sorted upper
indices are $(0,2)$ in both rotations and the lower ones are
$(1,2)$ and $(0,2)$. Yet $g_2=35/24$ has valuation $-1$.
This is why \eqref{eq:lowerdif} retains the coefficient itself.

\subsection{Sharp orders with a nontrivial lower parameter}
We give a case in which the shifted endpoint yields exact valuations
at every height and multiplier. Take
\[
 p=7,\quad x=x'=-1,\quad q=1,\quad
 \mathbf a=(1/3,1/3),\quad\mathbf b=(1,2/3).
\]
Both lists are fixed by dash. The indices are $(2,2)$ above and
$(6,4)$ below. Thus $s=s_1=1$, $e=0$, $h=1$, and the sorted
test just proved gives integrality. Here
\[
 g_n=\frac{(1/3)_n^2}{n!(2/3)_n},\qquad
 \widetilde g_n=\frac{g_n}{n+2/3},\qquad
 d_r=Z_{mp^r}-F\widetilde Z_{mp^{r-1}} .
\]
The determinant of $F$ has valuation one by
Theorem~\ref{thm:lowerdet}.

\begin{corollary}\label{cor:lowerseven}
For every $m,r\ge1$ and $0\le k\le5$ the column
\[
 \frac{\left(\prod_{i<k}(E-p^{1+i})d\right)_r}
 {(-1)^m g_m m^{1+k}p^{(1+k)r+k+\binom{k}{2}}}
\]
is integral and has the following two entries modulo $7$.
\[
 \begin{array}{c|rrrrrr}
 k&0&1&2&3&4&5\\\hline
 \text{value}&5&6&6&5&1&2\\
 \text{first moment}&2&6&3&1&0&1
 \end{array}
\]
Thus the displayed valuation is exact in eleven of the twelve
coordinates. For the first moment at order four there is a unique
$\xi\in\Z_7$, with $\xi\equiv36\bmod49$, such that the valuation
of the normalized entry is
\[
                  1+v_7(mp^{r-1}-\xi).
\]
In particular the gain is exactly one at every height $r\ge2$.
\end{corollary}

\begin{proof}
Write $H_0=-Q$ and
\[
 H_{i+1}(X)=p^{-i}H_i(pX)\Phi(X)-H_i(X).
\]
Induction shows that $H_i$ has order at least $i$ and coefficient
valuation at least $\omega_p(j+1)$ in degree $j$. Indeed the term
of degree $i$ cancels since $\Phi(0)=1$, and for $j\ge i$ the
factor $p^{j-i}$ is integral. The weight follows by convolution.
With $N=mp^{r-1}$, \eqref{eq:lowerendpoint} and
$g_{pn}=\Phi(n)g_n$ give
\[
 \left(\prod_{i<k}(E-p^{1+i})d\right)_r
     = p^{k+\binom{k}{2}} N H_k(N)(-1)^N g_N .
\]
This is immediate for $k=0$ and the next factor gives the defining
recursion for $H_{k+1}$. Since $\Phi\equiv1\bmod p$,
$g_N/g_m\equiv1\bmod p$ and $(-1)^N=(-1)^m$. Hence the column
in the statement reduces to $H_k(N)/(N^kp^{k+1})$ modulo $p$.

For completeness the small coefficient calculation can be reproduced
as follows. Work modulo $7^8$ and keep degrees through $15$ in the
scaled digit symbols of Theorem~\ref{thm:lower}. The discarded
terms are zero at this precision since $\omega_7(16-1)\ge8$.
Interpolate $C_0,C_1,\Phi$ at $0,1,\ldots,15$ using
$\sum_{j=0}^{15}\binom Xj\Delta_+^j$ applied to the respective
values at zero, with samples modulo $7^{8+v_7(15!)}$.
This preserves the coefficient precision by polynomial division
by the monic product of the $16$ linear factors. For each $C_i$
remove terms in descending degree $l\ge2$, subtracting its current
coefficient of $X^l$ times
\[
 \frac{X(X+2/3)X^{l-2}+(X+1/3)^2(X+1)^{l-2}}{2}.
\]
The same coefficient divided by $2$ is the entry at degree $l-2$
of $Q_i$. Apply the recursion for $H_i$ through order five. The
vectors $[X^k]H_k/p^{k+1}$ modulo $7$ give the displayed columns,
and $[X^6]H_5\equiv0\bmod 7^7$ in both coordinates. This last check
is needed since $\omega_7(7)=\omega_7(6)$. All other higher terms
vanish after normalization by the weight alone, including those
of degree at least seven since $\omega_7(8)=7$.

For the second coordinate of $H_4$, denoted by $H_{4,1}$, the same
computation through degree seven gives
\[
 R_4(X)=\frac{H_{4,1}(X)}{7^6X^4}
        \equiv 8+34X+42X^2\pmod {49}.
\]
This is a coefficientwise congruence since $\omega_7(9)=8$ controls
the terms from degree eight of $H_{4,1}$ on. In particular $R_4$
is integral and reduces to $1-X$. Hensel lifting gives a unique
root $\xi$ with $\xi\equiv1+R_4(1)\equiv36\bmod49$. As in
Theorem~\ref{thm:twoseeds}, the difference quotient at this root
is a unit throughout $\Z_7$. The normalized first moment equals
$7R_4(N)g_N/g_m$, giving the asserted valuation. The convention
$v_7(0)=+\infty$ applies. We do not know whether $\xi$ is a positive
integer. The script \texttt{lower\_transfer.py} performs the same calculation
at higher precision and checks initial heights by direct summation.
\end{proof}

\subsection{Limitations and open problems}
The midpoint construction gives both complete moments for a single
Gauss series. Passing from such a transport to a new weighted product
of trinomials still requires a quotient, a compatible parameter map
and control of the smaller primitives. At singular reductions the
division used here can lose precision. Determining sharp high-order
weights and the first nonvanishing coefficient in
Theorem~\ref{thm:slope} uniformly in the prime remain open.

\section{Lifting from an observed boundary}\label{sec:guide13}
V.~Men\dj{}u\v{s}i\'c's lifting question for the two sums of
Section~1 asks which relations between errors at successive lengths
$mp^r$ follow from an observed boundary when $m$ is fixed. Here we distinguish
the information supplied by the transition from extra cancellation
specific to a family.

Let $\mathcal O$ be a discrete valuation ring with uniformizer $\pi$
and valuation $v(\pi)=1$. For a row $u$ let $v(u)$ be the minimum of
its entry valuations with $v(0)=+\infty$. Fix integers $s\ge1,h\ge0$.
Take integral square matrices $J_i$ of a common size and integral
rows $c_i$ and consider
\[
 q_i=J_i q_{i-1}+\eta_i,\qquad
 y_i=c_iq_{i-1}+\xi_i,\qquad s\le i\le s+h.
\]
Here $q_{s-1}$ is any integral column. At each time the errors
may be chosen independently with $v(\eta_i)\ge u_i$,
$v(\xi_i)\ge w_i$ for nonnegative integral $u_i,w_i$.
Put $T(b,a)=J_bJ_{b-1}\cdots J_a$ for $b\ge a$, and the identity
for $b<a$. For integral $a_0,\ldots,a_h$ form the rows
\[
 R_t=\sum_{j=t}^{h}a_j c_{s+j}T(s+j-1,s+t),\qquad 0\le t\le h.
\]
\begin{theorem}[Exact precision from transition data]\label{t:guide13}
The greatest universal lower bound on $v(\sum_{j=0}^h a_jy_{s+j})$
equals
\[
 \min\left\{v(R_0),\
 \min_{1\le t\le h}\{u_{s+t-1}+v(R_t)\},\
 \min_{0\le j\le h}\{w_{s+j}+v(a_j)\}\right\}.
\]
An empty minimum is infinite. The result allows noncommuting
transitions, different observations and singular matrices.
\end{theorem}
\begin{proof}
For $j=0$ the incoming state is $q_{s-1}$. At $j+1$, multiplying
the incoming state by $J_{s+j}$ adds exactly one factor on the
left of each product, and the new error has empty product.
Induction gives
\[
 q_{s+j-1}=T(s+j-1,s)q_{s-1}
 +\sum_{t=1}^{j}T(s+j-1,s+t)\eta_{s+t-1}.
\]
Insert this equality into each observation and interchange the
finite sums. The result is
\[
 R_0q_{s-1}+\sum_{t=1}^h R_t\eta_{s+t-1}
 +\sum_{j=0}^h a_j\xi_{s+j}.
\]
The ultrametric inequality proves the bound. To attain any finite
minimum in the first row use a coordinate vector realizing its
smallest valuation. For the second term use that vector scaled by
$\pi^{u_{s+t-1}}$ in the indicated error. For the last term use
$\pi^{w_{s+j}}$ in its scalar slot. In each construction set all
other free data equal to zero. If every term has infinite valuation
the expression vanishes identically.
\end{proof}

\begin{corollary}[The original transfer and its scale]\label{c:guide13}
Let $d_r=W_r-p\sigma W_{r-1}$ and suppose for all $r\ge1$ that
\[
 Q_r=p^bJQ_{r-1}+O(p^{(b+d)r}),\qquad
 d_r=p^bcQ_{r-1}+O(p^{(b+d)r})
\]
with integral $Q_0,J,c$, $b,d\ge1$ and entrywise bounds.
For every $P(X)=\sum_{j=0}^h a_jX^j\in\Z_p[X]$ with $cP(J)=0$,
\[
 v_p(d_r)\ge br,\qquad
 \sum_{j=0}^h a_jp^{b(h-j)}d_{r-h+j}\equiv0
                 \pmod {p^{(b+d)r-dh}}\quad(r>h).
\]
\end{corollary}
\begin{proof}
Induction gives $Q_i\in p^{bi}\Z_p^n$. Divide the two relations
at $i$ by $p^{bi}$ and use $q_i=Q_i/p^{bi}$ and $y_i=d_i/p^{bi}$.
The observations are integral. Both errors have valuation at least
$di$. In the theorem $R_0=cP(J)=0$ and all other rows are integral.
The bound is at least $ds$ for $s=r-h$. Multiplying the observed
sum by $p^{br}$ gives the exponents displayed.
\end{proof}
For N6 the scale is $(b,d)=(2,1)$.
For $J^2=I$ one gets $d_r-p^4d_{r-2}\in p^{3r-2}\Z_p$.
If $cJ=c$ one gets $d_r-p^2d_{r-1}\in p^{3r-1}\Z_p$ even when
$J\ne I$. For example $J=\operatorname{diag}(1,-1)$ and $c=(1,0)$
give the second case, whereas $c=(1,1)$ requires the two factors
over $\Q_p$. For an actual sum the errors need not be independent.
The endpoint calculations above explain why its precision can
exceed this universal bound.

\subsection{An exact test when the endpoint errors are linked}
\label{s:linked16}
A difficulty with the unrestricted minimum is that the same
primitive can contribute to several errors. For example, the normalized
successive differences in \cite[Theorem~19.1]{CompII} are values of one
analytic function on a geometric progression. We give a test
which keeps these dependencies. It also permits a prescribed
set of starting columns as in \cite[\S15.3]{CompIV}.

Write $x=(q_{s-1},\eta_s,\ldots,\eta_{s+h-1},
\xi_s,\ldots,\xi_{s+h})^{\mathsf t}$, arranging its blocks as
a single column. Let $D$ be the integral matrix taking $x$ to
the column of observations in Theorem~\ref{t:guide13}. In
particular the row of $a^{\mathsf t}D$ is the concatenation
$(R_0,\ldots,R_h,a_0,\ldots,a_h)$. Let the admissible data form
a nonempty subset $\mathcal X$ of the integral columns and
let $B$ have columns generating $\langle\mathcal X\rangle_{\mathcal O}$.
There is always a finite choice since a submodule of a finite
free module over a discrete valuation ring is finitely generated.

\begin{proposition}[Best monic filter for prescribed data]\label{p:linked16}
The exact uniform precision for $a$ is $v(a^{\mathsf t}DB)$.
Write $DB=\binom{A}{b}$ with last row $b$. Take invertible
integral $P,Q$ with $PAQ$ in Smith form, with nonzero entries
$\pi^{d_1},\ldots,\pi^{d_r}$ in order. Put $c=bQ$. Among all
integral filters with $a_h=1$ the best precision equals
\[
 \min\Big(\{v(c_i):1\le i\le r,\ v(c_i)<d_i\}
         \cup\{v(c_i):i>r\}\Big),
\]
with the empty minimum infinite.
\end{proposition}
\begin{proof}
A scalar linear functional takes values in $\pi^t\mathcal O$ on
a set exactly when it does so on the span. Apply this for each
$t$ to obtain the first assertion, using the columns of $B$.
Right multiplication by $Q$ preserves the minimum valuation in
both directions, since $Q$ and $Q^{-1}$ are integral.
As the preceding $h$ coefficients vary they add any member of
the row span of $PAQ$ to $c$. In the first $r$ positions the
available changes are independent multiples of $\pi^{d_i}$.
They cancel $c_i$ exactly if $v(c_i)\ge d_i$, and otherwise
cannot change its valuation. The remaining positions are fixed.
These simultaneous choices attain the bound, including the zero
row when the minimum is infinite.
\end{proof}

For an affine family $x=x_*+B_0 z$ with unrestricted integral $z$
one can take $B=(x_*,B_0)$ by subtracting the value at zero.
For example, let $h=1$, take a scalar state with $J_s=c_s=c_{s+1}=1$
and $\eta_s=0$. If $\xi_{s+1}=\xi_s+\pi^t z$ with $t>0$ and
arbitrary integral $z,\xi_s$, the filter $(-1,1)$ gives exactly
$\pi^t z$. No monic filter can improve it because $z$ occurs
only in the last slot. If the two scalar errors were independently
arbitrary, the best guaranteed precision would instead be zero.
For infinitely many inputs this proposition still requires the
span or its reduction at the requested precision. An arbitrary
sampling of columns need not generate it.

\section*{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{V/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

All scripts below are in the folder \texttt{V}. Use Python 3.11
or later without optimization. The symbolic checks use SymPy 1.14.
The tables and the exceptional example at $17$ involve finite
arithmetic. The general sign proof, the transfer formulas and
the eventual slope argument are independent of those tables.

The independent rational check \texttt{boundary\_rows.py} constructs
the shift and derivative on raw moments over $\mathbb Q(x)$, verifies
the two N6 specializations, the four global N16 differences, the
top quotient and the third-order pullback. The script
\texttt{verify\_midpoint.py} checks the norms, the two specialized
derivatives and the value of the elliptic variable by exact arithmetic
in the quadratic field.
For the numerical examples, \texttt{boundary\_seeds.py} computes the sums
directly. It uses $C_n=T_n(2,1)$, the three-term recurrence and
one more digit than the largest tested exponent. The script \texttt{verify\_residue\_digits.py} computes the two sets
of forbidden digits by the same guarded recurrence, evaluating the
prefixes at all required lengths. It also checks the digit formula
directly on multipliers with more than one digit. Only the finite
residues enter the two tables. The argument for arbitrarily many
digits is Theorem~\ref{thm:lastdigit}.

The programs \texttt{cert/trinom.cpp} and \texttt{cert/trinom.py}
provide an independent guarded computation of both tables and the
first three residues $8,0,8$ at $p=17$ in N16. The calculation
of \eqref{eq:parity} uses \texttt{reflection\_heights.py}, which
goes through $17^6$ terms and also bounds the corresponding real sum. The independent real checks are optional.
The script \texttt{reflection\_gauss.py} computes
\eqref{eq:gaussdiv} directly at the midpoint from rational
interpolation. Through degree $16$ the discarded coefficients have
valuation at least $\omega_p(17)\ge8$ at all odd primes. Replacing
higher monomials by their remainders modulo $\prod_{i=0}^{16}(X-i)$
preserves this precision, as does the unit-pivot division. At 108
prime--parameter pairs the determinant, reflected shape and unit
entry were checked modulo $p^8$, with 724 pairs of truncations
checked by direct summation. These computations include terminating
parameters. The script \texttt{reflection\_rank.py} uses the same
division through degree $2L$ modulo $p^L$, with $L=\binom d2+4$.
It checks 72 determinants in ranks one through six and 1,260
individual moments with moving upper parameters, including cases
where the shorter parameter products vanish. In computing the
interpolating polynomial from values modulo $p^{L+v_p((2L)!)}$,
binomial inversion loses at most $v_p((2L)!)$ digits. These are
independent checks of normalization.

For the two lower-parameter matrices, \texttt{lower\_transfer.py}
tests $165$ examples in ranks one through five at $3,5,7,11$,
including repeated roots of $D_{\mathbf c}$, nonzero initial terms
and negative partial-block valuations. It checks both determinant
formulas and $2{,}370$ individual moment identities for each map.
It also compares $40$ higher-difference coordinates in three
parameter orbits, including order zero. The digit samples use the original rising factorials. For target
precision $p^L$ the script interpolates the symbols scaled by $p^e$
through degree $D=2L+t$. Indeed for $l>D$ the coefficient bound
$\omega_p(l-t+e)\ge(l-t+e)/2$ suffices. It keeps $v_p(D!)$ guard
digits in the samples and clears the denominators of the compared
short coefficients before testing the congruences. Vanishing of a
computed residue alone would not decide singularity. The exact
criterion comes from Theorem~\ref{thm:lowerdet}.

For an independent check of the two examples and tighter real bounds,
use Python 3.11 or later with assertions enabled. The commands
\texttt{python -B lower\_sign.py} and
\texttt{python -B lower\_transfer.py} use only the standard library.
An optional sharper check in the first script gives
$170<S_n<371$ and $35<S_n<52$, respectively. It sums the first
200 terms exactly and bounds the absolute tail by
\[
 u^{200}\left(\frac{200a+b_*}{1-u}+\frac{au}{(1-u)^2}\right),
 \qquad u=\frac{4\cdot42^2}{8800}\ \text{or} \frac{16\cdot59^2}{60000}.
\]
This follows by summing $(aj+b_*)u^j$ using the moment bounds in
Proposition~\ref{prop:sign}. The second script
starts from the original factorial products. It tests the repeated
roots, the initial endpoint when no lower parameter equals one and
the singular changes of moments. For Corollary~\ref{cor:lowerseven}
the program also checks the four coefficients of $R_4$ modulo $49$.
The argument at every height uses the exact recursion in the proof.

\section*{Provenance statement}
The draft was prepared with ChatGPT and Codex assistance for derivations,
computations and exposition. The exact arithmetic checks concern
the specified rational identities and finite residues. They do not
provide a formal verification of the analytic arguments. Both authors have approved this version for public dissemination.

\end{document}